\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.86in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174C6D}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{mainthm}{Main Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{finiteprop}[theorem]{Computational Proposition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathsf{E}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\Mk}{\mathrm{Mk}}
\newcommand{\len}{\ell}
\newcommand{\lb}{\log_2}
\newcommand{\Pth}{P}
\newcommand{\evP}{\textup{[P]}}
\newcommand{\evC}{\textup{[C]}}
\newcommand{\evL}{\textup{[L]}}
\newcommand{\Jset}{J}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}

\begin{document}

\title[Multiplicity spectra for four-site wire costs]{Multiplicity spectra and geometric rigidity\\ for four-site shared-index wire costs}

\author{Xi-jia SHEN}
\date{27 December 2026}

\begin{abstract}
Place four distinct labelled points in the Euclidean plane and ask for a single
tensor network, with one shared index of positive integer width $w_e$ on each of
the six pairs and arbitrary complex-linear maps at the points, whose contraction
is exactly the diagonal tensor $\sum_{i=1}^4 e_i^{\otimes 4}$. Charge
$\sum_e d_e\log_2 w_e$, where $d_e$ is the Euclidean length of the pair. We
determine the feasible width lists (a crossing-product criterion over all
partitions of the four sites), show that the least price is twice the length of
a minimum spanning tree with the optimal lists being exactly overlays of two
minimum spanning trees, and give an exact formula for the least strictly larger
price. Our main result is the complete joint spectrum of three multiplicities:
the number $m$ of minimum spanning trees, the number $n$ of optimal width lists,
and the number $r$ of width lists at the next distinct price. Exactly $50$
triples $(m,n,r)$ occur, and $r$ takes exactly the values
$1,\dots,17,19,20,21,22,24,34$. Refining $r$ by the width product
($64$, $72$ or $80$) of the competing lists gives exactly $80$ tuples. Finally we
prove a sharp rigidity threshold: every value $1\le r\le 15$ is realised by a
one-parameter family of pairwise non-similar configurations, whereas all
configurations with $r\ge 16$ fall into exactly ten similarity classes. All
results concern exact realizations; the partition criterion fails for
approximate (border) realizations. The proofs combine conventional arguments
with an exhaustive finite enumeration whose content we state precisely. The
principal counts are also formalized in Lean~4; we rebuilt the formal
development, replayed it with a fresh kernel check, and describe exactly which
statements it covers.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
The model is motivated by geometry-weighted shared-index costs in Euclidean and arithmetic tensor geometry \cite{OpenAI2026Euclidean,OpenAI2026ATG}. Here we restrict attention to a finite, exact, single-term four-site model and study the multiplicities of its first two distinct prices.

A classical observation is that the cheapest way to connect points in the plane
with independently priced wires is governed by minimum spanning trees. In the
model studied here the wires are \emph{shared tensor indices}: every pair of the
four sites carries one index of positive integer width, the sites apply
arbitrary complex-linear maps, and the network must reproduce a prescribed
tensor exactly. The price of an index of width $w$ on a pair at distance $d$ is
$d\log_2 w$, the number of bits it carries weighted by its length. The target is
the four-party diagonal $D=\sum_{i=1}^4 e_i^{\otimes4}$, the simplest tensor that
forces every site to ``know'' a common label among four.

Once one knows that the minimum price is twice the minimum spanning tree length
(Theorem~\ref{thm:minimum}), it is natural to ask what the \emph{next} distinct
price looks like and, above all, how many width lists tie there. This is where
the arithmetic of the widths enters: the competing mechanisms are a two-tree
overlay using a slightly longer tree, a list of width product $72$ exploiting a
tie between edge lengths and costing $\log_2(9/8)$ bits per unit length, and a
list of width product $80$ that widens a shortest edge from $4$ to $5$ at a
cost of $\log_2(5/4)$ bits per unit length. The interplay between these
irrational increments and Euclidean geometry produces a rigid and surprisingly
irregular finite pattern of tie multiplicities. The purpose of this paper is to
determine that pattern completely and to show that its upper part forces the
geometry.

\subsection{Results in brief}
Let $m$ be the number of minimum spanning trees, $n$ the number of width lists of
minimum price, and $r$ the number of width lists at the least strictly greater
price. All counts are of \emph{distinct labelled width lists}, not of
realizations.

\begin{mainthm}[Joint spectrum; Theorem~\ref{thm:joint}]
Exactly $50$ triples $(m,n,r)$ occur, listed in Table~\ref{tab:joint}. The set of
attained values of $r$ is $\{1,\dots,17\}\cup\{19,20,21,22,24,34\}$.
\end{mainthm}

Refining $r=x+y+z$ according to the width products $64,72,80$ of the competing
lists, exactly $80$ tuples $(m,n,x,y,z)$ occur, and all three products are
simultaneously present only at $(3,6,5,3,6)$ (Theorem~\ref{thm:refined}). The
geometric counterpart is a sharp threshold (Theorem~\ref{thm:rigidity}): for
each $1\le r\le15$ there is a family of pairwise non-similar configurations
indexed by a real interval, while for $r\ge16$ there are exactly ten
configurations up to similarity (including reflection) and relabelling.

\subsection{Organization and evidence}
Section~\ref{sec:model} fixes the model and states all results. The conceptual
results---the feasibility criterion, the minimum and second prices, the
classification of second-price lists and the structure lemmas used for
counting---are proved in Sections~\ref{sec:feas}--\ref{sec:structure} by
conventional arguments. Section~\ref{sec:caseB} treats the configurations in
which every edge is ``available'' by a Euclidean argument. The remaining case is
reduced in Section~\ref{sec:caseA} to an explicitly stated finite proposition
about families of spanning trees of $K_4$, which is verified by exhaustive
computer enumeration. Realizations (Section~\ref{sec:realize}) are explicit
configurations whose prices were checked by exact rational interval arithmetic in the source
records. Section~\ref{sec:rigidity} proves the rigidity threshold.

Throughout we mark each result by its evidence type:
\evP\ a complete proof is given in this paper;
\evC\ the proof relies, at the indicated step, on an exhaustive finite
computation whose finite statement is given explicitly;
\evL\ the source records contain a Lean~4 declaration of the statement, which we
name. For this paper the full formal development was rebuilt from pinned
inputs and replayed by a fresh kernel check, and the axioms of $34$ key cited
declaration were inspected (Section~\ref{sec:repro}). An \evL\ tag means that
the \emph{named declaration} is kernel-checked, with the precise scope recorded
in Section~\ref{sec:repro}. It does not mean that every sentence of the proof
in the paper is formalized; two steps, the passage from equal normalized
distances to similarity and the continuity of the flexible families, are
proved here conventionally and are not part of any Lean statement.

\section{Model, notation and statements}\label{sec:model}

\subsection{Sites, edges and trees}
The sites are $1,2,3,4$, placed at distinct points of $\R^2$; collinear
placements are allowed. The edge set is $\E=\{12,23,34,13,24,14\}$, always listed
in this order. Write $d_e>0$ for the Euclidean length of $e$, $s=\min_e d_e$, and
$\cT$ for the $16$ spanning trees of $K_4$, viewed as $3$-element subsets of
$\E$. For $T\in\cT$ put $\len(T)=\sum_{e\in T}d_e$, let $L=\min_{T\in\cT}\len(T)$
and let $\cS=\{T:\len(T)=L\}$ be the set of minimum spanning trees, $m=|\cS|$.
For $T\in\cT$ and $f\notin T$ let $\Pth_T(f)\subseteq T$ be the set of edges of
the path in $T$ joining the endpoints of $f$; thus $T-i+f\in\cT$ if and only if
$i\in \Pth_T(f)$.

\subsection{The tensor model}\label{subsec:tensor}
A \emph{width list} is $w=(w_e)_{e\in\E}\in\Z_{>0}^{\E}$; width $1$ means the
edge is absent. For a site $v$ let $I_v=\prod_{e\ni v}[w_e]$, where
$[k]=\{1,\dots,k\}$. A \emph{local map} at $v$ is a complex matrix
$M_v\in\C^{4\times I_v}$. The network contracts all shared indices:
\[
N(i_1,i_2,i_3,i_4)=\sum_{x\in\prod_{e\in\E}[w_e]}\ \prod_{v=1}^4 M_v\bigl[i_v,\ x|_v\bigr],
\]
where $x|_v$ is the restriction of $x$ to the edges at $v$. The list $w$ is
\emph{feasible} if some choice of local maps gives $N=D$, i.e.\
$N(i_1,\dots,i_4)=1$ when $i_1=i_2=i_3=i_4$ and $0$ otherwise. There is a single
term, there are no auxiliary sites, and equality is exact. All constructions
below use $0/1$ matrices, so all statements remain true for real local maps.

\subsection{Prices and multiplicities}
The \emph{price} of $w$ is $c(w)=\sum_{e}d_e\lb w_e$. Put
\[
\eta=\lb\tfrac54\approx0.321928,\qquad \tau=\lb\tfrac98\approx0.169925,
\qquad b=\lb 3,\qquad \lambda=2-b,
\]
so that $\tau=2b-3=1-2\lambda$. The \emph{first price} is
$c_1=\min\{c(w):w\text{ feasible}\}$, the \emph{second price} is
$c_2=\min\{c(w):w\text{ feasible},\ c(w)>c_1\}$ (both exist; see
Theorem~\ref{thm:second}), and $\delta=c_2-c_1>0$. We set
\[
n=\#\{w \text{ feasible}: c(w)=c_1\},\qquad r=\#\{w\text{ feasible}: c(w)=c_2\},
\]
and $r=x+y+z$ where $x,y,z$ count the lists at price $c_2$ with width product
$\prod_e w_e$ equal to $64$, $72$, $80$ respectively (Theorem~\ref{thm:lists}
shows no other product occurs). All six quantities are invariant under
similarity and under relabelling of the sites.

For trees $T,U\in\cT$ put
\[
\Jset(T,U)=\bigl(2^{\mathbf 1[e\in T]+\mathbf 1[e\in U]}\bigr)_{e\in\E},
\qquad \Jset(\mathcal X,\mathcal Y)=\{\Jset(T,U):T\in\mathcal X,\ U\in\mathcal Y\}.
\]
Note $\prod_e \Jset(T,U)_e=64$ and $c(\Jset(T,U))=\len(T)+\len(U)$.

\subsection{Statements}

\begin{theorem}[Feasibility]\label{thm:feasibility}
\evP\ \evL\
A width list $w$ is feasible if and only if for every partition $\mathcal P$ of
$\{1,2,3,4\}$ into $k$ nonempty blocks,
\[
W(\mathcal P):=\prod_{e\text{ crossing }\mathcal P}w_e\ \ge\ 4^{k-1}.
\]
Moreover every feasible list has a realization in which each row of each local
map is a standard coordinate functional.
\end{theorem}

\begin{remark}[Exactness is essential]\label{rem:exact}
At three sites with widths $e,h,l$ the shared-index tensor is the matrix
multiplication tensor $\langle e,h,l\rangle$, so three-site feasibility asks
whether its (exact) subrank is at least $4$. For $\langle 2,2,3\rangle$ the
crossing product is $12<16$, so Theorem~\ref{thm:feasibility} (in its
three-site form, Lemma~\ref{lem:three}) gives subrank at most $3$; yet the
\emph{border} subrank of $\langle 2,2,3\rangle$ equals $4$
\cite[Thm.~3]{KoppartyMoshkovitzZuiddam2023}, following
\cite{Strassen1987Relative}. Hence the partition criterion fails for
approximate (border) realizations, and the arguments below use exact vanishing
of coefficients in an essential way. Asymptotically the picture changes again:
for many copies only two-part cuts matter \cite{VranaChristandl2017GHZshares}.
\end{remark}

\begin{theorem}[Minimum]\label{thm:minimum}
\evP\ \evL\ For every feasible $w$,
\begin{equation}\label{eq:productbound}
c(w)\ \ge\ 2L+s\lb\frac{\prod_e w_e}{64}.
\end{equation}
Consequently $c_1=2L$, and the lists of price $2L$ are exactly the overlays
$\Jset(T,U)$ with $T,U\in\cS$ (repetition allowed). In particular
$n=|\Jset(\cS,\cS)|$, and the optimal list is unique iff the minimum spanning
tree is unique.
\end{theorem}

Fix any $T\in\cS$ and let $G(T)$ be the finite multiset of positive reals
consisting of
\begin{enumerate}[label=(G\arabic*)]
\item $s\eta$;
\item $d_f-d_i$ for every $f\notin T$ and $i\in\Pth_T(f)$ with $d_i<d_f$;
\item $d_f\tau$ for every $f\notin T$ such that two distinct edges of
$\Pth_T(f)$ have length $d_f$.
\end{enumerate}

\begin{theorem}[Second price]\label{thm:second}
\evP\ \evL\ For every $T\in\cS$, $c_2=2L+\min G(T)$. In particular
$0<\delta\le s\eta<s/3$.
\end{theorem}

\begin{theorem}[Second-price lists]\label{thm:lists}
\evP\ \evL\ Every list at price $c_2$ has width product $64$, $72$ or $80$, and:
\begin{enumerate}[label=(\alph*)]
\item the product-$64$ lists at $c_2$ are exactly $\Jset(\cS,\cU)$, where
$\cU=\{U\in\cT:\len(U)=L+\delta\}$;
\item the product-$72$ lists at $c_2$ with four active edges are exactly the
lists $\omega(T,g,f)$ (width $4$ on $g$, $3$ on both edges of $T-g$, $2$ on
$f$, $1$ elsewhere) for which $T\in\cS$, $g\in T$, $f\notin T$,
$T-g\subseteq\Pth_T(f)$, both edges of $T-g$ have length $d_f$, and
$d_f\tau=\delta$;
\item the product-$72$ lists at $c_2$ with five active edges are exactly the
\emph{splits} of the lists in (b): replace the $4$ on $g$ by $2$ and put $2$ on
an edge $e\notin T\cup\{f\}$ with $d_e=d_g$;
\item the product-$80$ lists at $c_2$ exist only if $\delta=s\eta$, and then
they are exactly the lists obtained from an optimal list by raising a width $4$
on an edge of length $s$ to $5$.
\end{enumerate}
\end{theorem}

The next theorem is the principal result of the paper.

\begin{theorem}[Joint spectrum]\label{thm:joint}
\evC\ \evL\ As the four distinct points range over $\R^2$, the triple $(m,n,r)$
takes exactly the $50$ values in Table~\ref{tab:joint}. The pair $(m,n)$ takes
exactly the eight values
\[(1,1),\ (2,3),\ (3,6),\ (4,9),\ (4,10),\ (5,14),\ (6,18),\ (8,31),\]
and $r$ takes exactly the $23$ values $1,\dots,17,19,20,21,22,24,34$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{The $50$ attained triples $(m,n,r)$.}\label{tab:joint}
\begin{tabular}{rrl}
\toprule
$m$ & $n$ & attained values of $r$\\
\midrule
1 & 1 & 1, 2, 3, 4, 5, 6, 7, 8\\
2 & 3 & 2, 3, 4, 5, 6, 7, 8, 10, 12, 14, 16\\
3 & 6 & 3, 5, 6, 8, 9, 10, 11, 12, 14, 15, 22\\
4 & 9 & 4, 6, 9, 10, 12, 13, 15, 19, 21\\
4 & 10 & 12, 24\\
5 & 14 & 6, 11, 14, 17, 20\\
6 & 18 & 9, 10, 19\\
8 & 31 & 34\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Refined spectrum]\label{thm:refined}
\evC\ \evL\ The tuple $(m,n,x,y,z)$ takes exactly the $80$ values in
Table~\ref{tab:refined}. All three of $x,y,z$ are positive only for
$(m,n,x,y,z)=(3,6,5,3,6)$.
\end{theorem}

Two placements have the \emph{same shape} if, after a permutation of the sites
and after dividing each by its shortest distance, their six distances coincide.
By Lemma~\ref{lem:gram} this is the same as similarity (including reflections)
modulo relabelling.

\begin{theorem}[Rigidity threshold]\label{thm:rigidity}
\evC\ \evL\
\begin{enumerate}[label=(\alph*)]
\item For each $1\le r\le15$ there is a continuous family of placements, indexed
by a nondegenerate real interval, with second multiplicity $r$ and pairwise
different shapes. (The Lean statement asserts an interval-indexed family with
pairwise different shapes; continuity is proved here conventionally.)
\item The placements with $r\ge16$ have exactly ten shapes in total; they are
listed in Table~\ref{tab:ten}. Among them, the pair $(n,r)$ determines the shape
except for $(n,r)=(6,22)$, where two shapes occur, distinguished by whether the
two shortest edges share an endpoint.
\item If three pairwise different shapes have the same value of $r$, then
$1\le r\le 15$.
\end{enumerate}
\end{theorem}

\begin{remark}
The value $r=15$ deserves comment: the triple $(3,6,15)$ is realized only in the
``all-available'' regime of Section~\ref{sec:caseB}, by a configuration in which
an edge that is absent from every minimum tree nevertheless matters at the next
price. A naive reduction discarding such edges loses it.
\end{remark}

\section{The feasibility criterion}\label{sec:feas}

\subsection{Necessity}

\begin{lemma}[Cuts]\label{lem:cut}
If $w$ is feasible then $W(\{X,X^c\})\ge4$ for every nonempty proper
$X\subset\{1,2,3,4\}$.
\end{lemma}
\begin{proof}
Group the labels of the sites in $X$ as row indices and the others as column
indices. Summing first over the indices internal to $X$ and to $X^c$ writes the
flattening of $N$ as a product of a $4^{|X|}\times W$ matrix and a
$W\times4^{|X^c|}$ matrix, $W=W(\{X,X^c\})$, the inner index running over the
values of the crossing indices. The flattening of $D$ has rank $4$. Hence
$W\ge4$.
\end{proof}

\begin{lemma}[Three sites]\label{lem:three}
Consider three sites $A,B,C$ with widths $a=w_{BC}$, $b=w_{CA}$, $c=w_{AB}$ and
arbitrary local maps realizing $\sum_{i=1}^4e_i^{\otimes3}$. Then
$ab,bc,ca\ge4$ and $abc\ge16$.
\end{lemma}
\begin{proof}
The pair products are cut bounds as in Lemma~\ref{lem:cut}. Suppose $bc=4$. Then
the $4\times4$ local matrix at $A$ has full rank (the flattening at $A$ has rank
$4$), so after replacing $M_A$ by the identity and applying $M_A^{-1}$ to the
output we may assume that the label at $A$ is a pair $(\beta,\gamma)$ with
$\beta\in[b]$, $\gamma\in[c]$, and that the target becomes $\sum_i u_i\otimes e_i\otimes e_i$ with
$u_i=M_A^{-1}e_i\ne0$ linearly independent (this tensor is no longer diagonal;
only the following consequences are used). For a label $i$ let $P_i\in\C^{c\times a}$ be the rows of $M_B$
with output $i$, reshaped (row index on $AB$, column index on $BC$), and
$Q_i\in\C^{b\times a}$ likewise for $M_C$. Then the coefficient at
$\bigl((\beta,\gamma),i,j\bigr)$ is the $(\gamma,\beta)$ entry of $P_iQ_j^{\top}$,
so $P_iQ_j^{\top}=0$ for $i\ne j$ and $P_iQ_i^{\top}\ne0$. Choose
$v_i\in\im Q_i^{\top}\subseteq\C^a$ with $P_iv_i\ne0$. If $\sum_j\alpha_jv_j=0$,
applying $P_i$ gives $\alpha_iP_iv_i=0$, so $\alpha_i=0$: the four $v_i$ are
independent and $a\ge4$, whence $abc\ge16$. If all three pair products are at
least $5$, then the smallest width is $1$, $2$ or $\ge3$, forcing $abc\ge25$,
$18$ or $27$ respectively.
\end{proof}

\begin{lemma}[Three blocks]\label{lem:threeblocks}
If $w$ is feasible then $W(\mathcal P)\ge16$ for every partition $\mathcal P$ into
three blocks. In particular, merging the endpoints of any edge $e$ shows
$\prod_{e'}w_{e'}\ge16\,w_e$.
\end{lemma}
\begin{proof}
For each block $X$ contract the indices internal to $X$ and keep only the
outputs in which all sites of $X$ carry the same label. This produces three
merged sites with linear maps from the crossing indices to $\C^4$, whose
contraction is the restriction of $D$ to label vectors constant on blocks,
namely the three-party diagonal. The widths between merged sites are the
products of the crossing widths. Apply Lemma~\ref{lem:three}. For the second
statement take the partition $\{\{u,v\},\{x\},\{y\}\}$ where $e=uv$.
\end{proof}

\begin{lemma}[Four blocks]\label{lem:four}
If $w$ is feasible then $\prod_ew_e\ge64$.
\end{lemma}
\begin{proof}
Let $P=\prod_ew_e$ and suppose $P<64$. By Lemma~\ref{lem:threeblocks}, every
$w_e\le3$. By Lemma~\ref{lem:cut} at singletons, each site has at least two
incident active edges (edges of width $>1$). Six active edges would give
$P\ge2^6$.

\emph{Five active edges.} Since $2^3\cdot3^2=72$, at most one width equals $3$.
The missing edge, say $CD$, leaves $C$ and $D$ of degree two, and at least one of
them, say $C$, has both incident widths equal to $2$. Then $M_C$ is an invertible
$4\times4$ matrix. Replace it by the identity on $I_C=[2]\times[2]$; the network
now computes $\sum_ie_i\otimes e_i\otimes g_i\otimes e_i$ (legs $A,B,C,D$) with
$g_i=M_C^{-1}e_i\ne0$. Contract the $C$ leg with a product covector
$\varphi\otimes\psi$; absorbing $\varphi$ into $M_A$ along $CA$ and $\psi$ into
$M_B$ along $CB$ yields a three-site network on $A,B,D$ computing
$\sum_i(\varphi\otimes\psi)(g_i)\,e_i^{\otimes3}$. Each
$(\varphi,\psi)\mapsto(\varphi\otimes\psi)(g_i)$ is a nonzero bilinear form, so
the product of the four is a nonzero polynomial and some $(\varphi,\psi)$ makes
all four coefficients nonzero. Rescaling at $A$ gives an exact three-site
diagonal with width product $P/4<16$, contradicting Lemma~\ref{lem:three}.

\emph{Four active edges.} The support is a $4$-cycle. Merging the endpoints of
an edge shows that any three of the cycle widths have product $\ge16$; with all
widths $\le3$ and $P<64$ the only possibility is $(2,3,3,3)$. Label the cycle
$A,B,C,D$ with $w_{DA}=2$ and $w_{AB}=w_{BC}=w_{CD}=3$, and write the local maps
as matrices $A_i\in\C^{2\times3}$, $B_j,C_k\in\C^{3\times3}$,
$D_l\in\C^{3\times2}$, so that
\[
\tr(A_iB_jC_kD_l)=\mathbf 1[i=j=k=l].
\]
Let $E_i=A_iB_i$ and let $O\subseteq\C^{2\times3}$ be the span of the
off-diagonal products $A_iB_j$, $i\ne j$. Pairing with $C_kD_k$ by the trace
form shows that $E_1,\dots,E_4$ are linearly independent modulo $O$.

If $\dim O\ge2$, the products $A_iB_j$ span all of $\C^{2\times3}$ (dimension
$6$). Since $\tr(A_iB_jC_kD_l)=0$ for $k\ne l$ and the trace pairing between
$\C^{2\times3}$ and $\C^{3\times2}$ is perfect, $C_kD_l=0$ for $k\ne l$, while
$C_kD_k\ne0$. As in Lemma~\ref{lem:three}, vectors $u_k\in\im D_k$ with
$C_ku_k\ne0$ are independent in $\C^3$, which is impossible for four vectors.
If $O=0$, the same argument applies to $A_iB_j$.

Suppose $O=\C R$ with $R\ne0$. If $\rank R=1$, write $R=\rho\sigma^{\top}$ and
choose a row vector $\ell\ne0$ with $\ell\rho=0$, so $\ell R=0$. For $i$ with
$\ell E_i\ne0$ choose $b_i$ with $\ell E_ib_i\ne0$. For the remaining $i$ we have
$\im E_i\subseteq\C\rho$; if $E_i$ vanished on $\ker R$ it would be a multiple of
$R$, contradicting $E_i\notin O$, so we may choose $b_i\in\ker R$ with
$E_ib_i\ne0$. We claim the four vectors $B_ib_i\in\C^3$ are independent. If
$\sum\alpha_iB_ib_i=0$, apply $\ell A_j$: since $\ell A_jB_i\in\ell O=0$ for
$i\ne j$ we get $\alpha_j\ell E_jb_j=0$, so $\alpha_j=0$ for all $j$ in the first
group. For $i$ in the second group and $j\ne i$, $A_jB_ib_i\in O\,b_i=\C Rb_i=0$;
applying $A_j$ for $j$ in the second group then gives $\alpha_jE_jb_j=0$. Thus
all $\alpha_j=0$, a contradiction.

If $\rank R=2$, we first find a row vector $\ell$ such that $\ell E_i$ and $\ell
R$ are independent for every $i$. For fixed $i$, if they were dependent for all
$\ell$, then taking $\ell=(1,0),(0,1),(1,1)$ and using that the rows $r_1,r_2$ of
$R$ are independent shows that the rows of $E_i$ are $\alpha r_1,\beta r_2$ with
$\alpha=\beta$, i.e.\ $E_i\in O$, a contradiction. Hence for each $i$ some
$2\times2$ minor of the matrix with rows $\ell E_i,\ell R$ is a nonzero
polynomial in $\ell$, and a common $\ell$ exists. Choose $b_i$ with $\ell
Rb_i=0\ne\ell E_ib_i$. Applying $\ell A_j$ to a relation $\sum\alpha_iB_ib_i=0$
gives $\alpha_j\ell E_jb_j=0$ for every $j$, so the four $B_ib_i\in\C^3$ are
independent, a contradiction. Recall that independence of the $E_i$ modulo
$O$ inside the six-dimensional space $\C^{2\times3}$ forces $\dim O\le2$, so
$\dim O\in\{0,1,2\}$, and each of these cases has been shown to be
contradictory. Hence $P\ge64$.
\end{proof}

\pagebreak[4]
\subsection{Sufficiency}
\begin{lemma}[Coordinate certificates]\label{lem:cert}
Suppose there are maps $f_e:[4]\to[w_e]$ such that a label vector
$(i_1,\dots,i_4)$ satisfies $f_e(i_u)=f_e(i_v)$ for every edge $e=uv$ only if it
is constant. Then $w$ is feasible, with single-coordinate rows. The same maps
certify every list $w'\ge w$ (entrywise).
\end{lemma}
\begin{proof}
At site $v$ let row $i$ be the coordinate functional of the tuple
$(f_e(i))_{e\ni v}\in I_v$. The coefficient of $(i_1,\dots,i_4)$ is the number of
global index assignments agreeing with all four selected tuples, which is $1$ if
the tuples are pairwise consistent on shared edges and $0$ otherwise. For
$w'\ge w$ use the same maps into the larger index sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:feasibility}]
Necessity is Lemmas~\ref{lem:cut}, \ref{lem:threeblocks} and \ref{lem:four}. For
sufficiency we construct certificates as in Lemma~\ref{lem:cert}; we write a map
$[4]\to[k]$ as the string of its values on $1,2,3,4$ (letters $0,1,\dots$).

\emph{Three sites.} Order the widths $x\le y\le z$. The conditions say that the
pair products are $\ge4$ and $xyz\ge16$. Hence, after renaming, $w$ dominates
one of the patterns $(w_{AC},w_{BC},w_{AB})=(4,4,1)$, $(4,2,2)$, $(3,3,2)$
(if $x=1$ then $y,z\ge4$; if $x=y=2$ then $z\ge4$; otherwise $x\ge2$ and
$y,z\ge3$). Certificates: $(0123,0123,0000)$; $(0123,0011,0101)$;
$(0112,0120,0011)$. The first two are immediate. In the third, if the labels at
$A,B$ are different but in the same $AB$-fibre $\{0,1\}$ or $\{2,3\}$, the
required pair $(f_{AC},f_{BC})$ at $C$ is one of $(0,1),(1,0),(2,2)$, none of
which is a column of $(0112,0120)$; if they are equal, the four columns are
distinct and force $C$ to agree.

\emph{Four sites, some width at least $4$.} Say $w_{AB}\ge4$. Merge $A,B$ into one site. The resulting
three-site list $(w_{AC}w_{BC},\,w_{AD}w_{BD},\,w_{CD})$ satisfies the three-site
conditions (they are four-site conditions for partitions keeping $A,B$ together),
so it has a certificate. Identify each bundled letter with a pair of letters on
the two constituent edges by a fixed bijection and put $f_{AB}=0123$. Equality on
$AB$ forces $i_A=i_B$, and then the two components reproduce the bundled
three-site condition, which forces a constant vector.

\emph{Four sites, all widths $\le3$.} Each site has at least two active edges.
If all six edges are active, use one bit on the path $12,23,34$ and the other
bit on the path $13,14,24$. If four are active, the support is a $4$-cycle with
all widths $3$ (as $2\cdot3^3<64$); along the cycle use the maps identifying
exactly the label pairs $\{0,1\},\{2,3\},\{0,2\},\{1,3\}$ in this order. For a
compatible vector, the labels at the two ends of each cycle edge are equal or
form that edge's identified pair. Going once around the cycle, the edges across
which the label changes therefore form a closed trail, without repeated edges,
in the graph on $\{0,1,2,3\}$ with edges $\{0,1\},\{2,3\},\{0,2\},\{1,3\}$, which
is a $4$-cycle. A nonempty such trail uses all four edges; in particular the
label changes across the first two consecutive site edges, so the common site
label lies in $\{0,1\}\cap\{2,3\}=\varnothing$. Hence the vector is constant. If five are active,
let $CD$ be the missing edge; since $3\cdot2^4<64$ at least two widths equal
$3$, and we certify the list obtained by keeping two of them and lowering the
others to $2$. If one outer vertex, say $C$, has both edges binary, put the two
bits of the label on $CA$ and $CB$; the triangle $ABD$ has widths $(3,3,2)$ in
some order, so its certificate forces $i_A=i_B=i_D$, and the bits force $i_C$.
Otherwise $AB$ is binary and each outer vertex has one ternary and one binary
edge; put $0011$ on $AB$, $0101$ on both binary outer edges, $0122$ on the
ternary edge at $C$ and $0012$ on the ternary edge at $D$. If $i_A\ne i_B$ lie in
$\{0,1\}$, the ternary edge at $C$ separates $0$ from $1$ and pins $i_C$ to one
of them while the binary edge at $C$ demands the other bit; this is impossible.
The same argument at $D$ excludes $i_A\ne i_B$ in $\{2,3\}$, and $f_{AB}$
excludes the remaining mixed pairs; when $i_A=i_B$ each outer pair identifies the
label uniquely.
\end{proof}

\begin{remark}
As an independent check, all $2{,}593$ feasible lists in $\{1,2,3,4\}^{\E}$
satisfy the explicit certificates above by direct evaluation of all $4^4$
coefficients, and there are exactly $236$ minimal feasible lists. \evC\
\end{remark}

\subsection{Consequences for small products}
\begin{lemma}\label{lem:small}
\evP\ Let $w$ be feasible with $P=\prod_ew_e$.
\begin{enumerate}[label=(\alph*)]
\item $P\ge64$, every $w_e\le P/16$, and if $P<81$ then $P\in\{64,72,80\}$.
\item If $P=64$ then $w=\Jset(T,U)$ for some $T,U\in\cT$; conversely every
$\Jset(T,U)$ is feasible.
\item If $P=72$, then either $w$ has four active edges with widths $4,3,3,2$,
whose support is a $4$-cycle (any placement) or a triangle with a pendant edge
carrying the $4$; or $w$ has five active edges with widths $3,3,2,2,2$ in any
placement. All such lists are feasible.
\item If $P=80$, then exactly one width is $5$, and lowering it to $4$ gives a
feasible list of product $64$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Lemmas~\ref{lem:four} and \ref{lem:threeblocks}. If $P<81$ then all widths
are $\le5$; if $P<80$ they are $\le4$, so $P$ is $3$-smooth, and the only
$3$-smooth integer in $(64,80)$ is $72$.

(b) All widths are powers of $2$ at most $4$. Regard exponents $k_e\in\{0,1,2\}$,
$\sum k_e=6$, as edge multiplicities; every two-part cut is crossed with total
multiplicity $\ge2$, so the support is connected and spanning. If three edges
are doubled they form a spanning tree $T$ and $w=\Jset(T,T)$. If two are doubled
and two single, the support is a $4$-cycle (the two trees are the cycle minus
one single edge and the cycle minus the other) or a triangle with pendant edge, the pendant edge being doubled by its
cut (take the pendant, the doubled triangle edge and one single edge in each
tree). If one edge is doubled the support is $K_4$ minus an edge $CD$: if $AB$
is doubled take $\{AB,AC,AD\}$ and $\{AB,BC,BD\}$; otherwise up to symmetry $AC$
is doubled and we take $\{AC,AB,BD\}$ and $\{AC,BC,AD\}$. With six single edges
take the paths $12,23,34$ and $13,14,24$. Conversely each spanning tree crosses
a partition into $k$ blocks in at least $k-1$ edges, so $W(\mathcal P)\ge
4^{k-1}$ for $\Jset(T,U)$.

(c) The widths lie in $\{2,3,4\}$ with product $2^33^2$, so the multiset is
$\{4,3,3,2\}$ or $\{3,3,2,2,2\}$. Three-block conditions read $P/w_e\ge16$ and
hold; the four-block condition holds; a two-part cut $\{u,v\}|\{x,y\}$ has
crossing product $72/(w_{uv}w_{xy})\ge72/12$. It remains to check singletons:
the product of the widths at each site must be $\ge4$. The support spans all four sites and is connected:
an isolated site violates its singleton cut, and a split of the sites into two
pairs leaves at most two edges, so removing two edges from $K_4$ cannot
disconnect it.
A connected spanning
support with four edges is a $4$-cycle (every site sees two widths, product
$\ge6$) or a triangle with a pendant edge, whose leaf forces the $4$ on the
pendant edge. With five active edges every site sees at least two widths.

(d) $80=16\cdot5$ and $w_e\le5$, so exactly one width is $5$ and the others are
powers of $2$ with product $16$. Lowering the $5$ to $4$ keeps every three-block
product $\ge64/4$ and the four-block product $64$; a two-part cut crossed by the
lowered edge had crossing product $5\cdot2^j\ge5$ and now has $4\cdot2^j\ge4$.
\end{proof}

\section{The minimum price}\label{sec:minimum}

We use three elementary facts about minimum spanning trees on the four sites.

\begin{lemma}\label{lem:mst}
\evP\
\begin{enumerate}[label=(\roman*)]
\item If $T\in\cS$, $f\notin T$ and $i\in\Pth_T(f)$, then $d_i\le d_f$.
\item Every $T\in\cS$ contains an edge of length $s$.
\item A spanning tree that is not minimum admits an exchange $T-f+i\in\cT$
with $d_i<d_f$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $T-i+f$ is a spanning tree. (ii) If $g\notin T$ has length $s$, then by (i)
all edges of $\Pth_T(g)\neq\varnothing$ have length $s$. (iii) Let $T^*\in\cS$
maximize $|T\cap T^*|$ and take $f\in T\setminus T^*$. The path
$\Pth_{T^*}(f)$ contains an edge $i\notin T$ joining the two components of
$T-f$, so $T-f+i$ and $T^*-i+f$ are spanning trees and $d_i\le d_f$ by (i). If
$d_i=d_f$ then $T^*-i+f\in\cS$ meets $T$ in more edges, a contradiction. Hence
$d_i<d_f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minimum}]
Relabel so that $12$ is a shortest edge and write $d_e=s+(d_e-s)$. Then
$c(w)=s\lb P+\sum_e(d_e-s)\lb w_e$, and the edge $12$ contributes nothing to the
second sum. Group the remaining edges into the bundles $\{13,23\}$,
$\{14,24\}$, $\{34\}$ and bound each bundle from below by its smaller length
minus $s$ times the logarithm of its width product. After merging $1$ and $2$,
the bundle products $W_1,W_2,W_3$ are the widths of a three-site list satisfying
Lemma~\ref{lem:three} (by Theorem~\ref{thm:feasibility}, these are four-site
conditions for partitions keeping $1,2$ together). Order the reduced bundle
lengths $0\le x\le y\le z$ with corresponding logarithms $X,Y,Z$. Then
$X+Y+Z\ge4$, $Y+Z\ge2$ (two edges of a triangle meet at a site) and $Z\ge0$, so
\[
xX+yY+zZ=x(X+Y+Z)+(y-x)(Y+Z)+(z-y)Z\ge2(x+y).
\]
The edge $12$ together with the shortest representatives of the two bundles
achieving $x$ and $y$ is a spanning tree of length $3s+x+y\ge L$. Hence
$c(w)\ge s\lb P+2(L-3s)$, which is \eqref{eq:productbound}.

Since $P\ge64$, $c(w)\ge2L$, with equality only if $P=64$. Then
$w=\Jset(T,U)$ by Lemma~\ref{lem:small}(b), and $c(w)=\len(T)+\len(U)=2L$
forces $T,U\in\cS$. Conversely each $\Jset(T,U)$ with $T,U\in\cS$ is feasible of
price $2L$. If $\cS=\{T\}$ the optimum is $\Jset(T,T)$; if $T\neq U$ are in
$\cS$ then $\Jset(T,T)\ne\Jset(U,U)$.
\end{proof}

\begin{remark}
On the planar configuration $A=(0,0)$, $B=(1,0)$, $C=(\tfrac12,\tfrac{\sqrt3}2)$,
$D=(\tfrac12,-\tfrac{\sqrt3}2)$ the list doubling $AB$ and using
$AC,AD,BC,BD$ once is optimal with five active edges, so optimal lists need not
be ``one tree doubled''.
\end{remark}

\section{The second price and its lists}\label{sec:second}

Throughout this section fix $T\in\cS$.

\begin{lemma}[Exchanges at product $64$]\label{lem:ex64}
\evP\ If $U\in\cT$ and $\len(U)>L$, then $\len(U)-L\ge d_f-d_i$ for some
$f\notin T$ and $i\in\Pth_T(f)$ with $d_i<d_f$. Consequently every list
$\Jset(X,Y)$ of price $>2L$ has price $\ge2L+\min G(T)$.
\end{lemma}
\begin{proof}
Induct on $|U\setminus T|\ge1$. Take $f\in U\setminus T$. Some $i\in\Pth_T(f)$
joins the two components of $U-f$, so $U'=U-f+i\in\cT$, and $d_i\le d_f$ by
Lemma~\ref{lem:mst}(i). If $d_i<d_f$ then
$\len(U)-L\ge\len(U)-\len(U')=d_f-d_i$. If $d_i=d_f$ then $\len(U')=\len(U)>L$ and
$|U'\setminus T|<|U\setminus T|$. For the consequence, at least one of $X,Y$ is
longer than $L$ and $c(\Jset(X,Y))-2L\ge\max(\len(X),\len(Y))-L$.
\end{proof}

\begin{lemma}[Price of a four-edge list]\label{lem:four72}
Let $w$ be a feasible four-edge list of product $72$, with binary edge $z$ and
quaternary edge $k$. Then $U:=\mathrm{supp}(w)-z\in\cT$, both ternary edges lie
on $\Pth_U(z)$, and
\begin{equation}\label{eq:price72}
c(w)=b\,\len(U)+\lambda d_k+d_z.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:small}(c) the support is a $4$-cycle or a triangle with
pendant $k$; in both cases deleting $z$ leaves a spanning tree and the cycle
minus $z$ consists of the two ternary edges (and $k$, in the cycle case). The
price formula is $b(d_{i_1}+d_{i_2}+d_k)+(2-b)d_k+d_z$.
\end{proof}

Call $(g,f)$ \emph{admissible on $T$} if $g\in T$, $f\notin T$ and
$T-g\subseteq\Pth_T(f)$.

\begin{lemma}[Exchange claim]\label{lem:exchange}
\evP\ For $w$ as in Lemma~\ref{lem:four72} there is an admissible pair $(g,f)$ on
$T$ with $d_g\le d_k$ and $d_f\le d_z+\len(U)-L$. Consequently
\begin{equation}\label{eq:72lower}
c(w)\ \ge\ 2L+\bigl(d_f-\lambda(d_{i}+d_{i'})\bigr)+(b-1)(\len(U)-L),
\end{equation}
where $T-g=\{i,i'\}$.
\end{lemma}
\begin{proof}
Let $C$ be the cycle of $\mathrm{supp}(w)=U+z$. For every $f\in C\setminus T$
(nonempty since $T$ is acyclic), either $f=z$ or $U-f+z\in\cT$; in both cases
$d_f\le d_z+\len(U)-L$. Candidate edges $g$: $k$ itself if $k\in T$, and otherwise
any edge of $\Pth_T(k)$; by Lemma~\ref{lem:mst}(i), $d_g\le d_k$. If for some
$f\in C\setminus T$ the cycle of $T+f$ is a $4$-cycle, every $g\in T$ is
admissible. Suppose instead that for every $f\in C\setminus T$ the cycle of $T+f$
is a triangle and that no candidate $g$ is admissible, i.e.\ every candidate lies
on $\Pth_T(f)$. If $k\notin T$, then $\Pth_T(k)\subseteq\Pth_T(f)$, which on four
vertices forces $k=f$; so $C\setminus T=\{k\}$ and $C$ is the triangle of $T+k$,
containing $k$. If $k\in T$ and $|C\setminus T|=1$, again $C$ is a triangle
containing $k$. But when $C$ is a triangle the quaternary edge is the pendant
edge, off $C$; contradiction. If $k\in T$ and $|C\setminus T|\ge2$, then for each $f\in C\setminus T$
the triangle $\Pth_T(f)+f$ contains $k$; distinct $f$ give distinct triangles,
and only two triangles of $K_4$ contain a given edge, so $|C\setminus T|=2$ and
$C\subseteq T+f+f'$ where $C\setminus T=\{f,f'\}$; their triangles both contain $k$ and share exactly $k$, and
the only cycle in $T+f+f'$ through both $f,f'$ is the $4$-cycle obtained by
deleting $k$. Then $C$ is a $4$-cycle avoiding $k$, whereas a $4$-cycle support
contains all four active edges; contradiction.

For \eqref{eq:72lower}, by \eqref{eq:price72},
$c(w)\ge b\len(U)+\lambda d_g+d_f-(\len(U)-L)=bL+\lambda d_g+d_f+(b-1)(\len(U)-L)$,
and $bL+\lambda d_g=2L-\lambda(d_i+d_{i'})$ because $L=d_g+d_i+d_{i'}$.
\end{proof}

\begin{remark}
The combinatorial content of Lemma~\ref{lem:exchange} (existence of the
admissible pair for each of the $16\cdot72=1{,}152$ pairs of a spanning tree and
a four-edge product-$72$ list) was also verified exhaustively, both in the source
records and by a separate re-implementation written for this paper.
\end{remark}

\begin{lemma}[Ties]\label{lem:ties}
\evP\ Let $f\notin T$ and let $i,i'$ be two distinct edges of $\Pth_T(f)$ with
lengths $x,y$. Then $I:=d_f-\lambda(x+y)\ge\min G(T)$, with $I=d_f\tau\in G(T)$ if
$x=y=d_f$ and $I>\min G(T)$ otherwise.
\end{lemma}
\begin{proof}
We have $s\le x,y\le d_f=:z$ by Lemma~\ref{lem:mst}(i). If $x=y=z$ then
$I=z(1-2\lambda)=z\tau$, an entry of type (G3). Suppose $x<z$; then
$z-x\in G(T)$. If $4x\le3z$ then, using $y\le z$ and $s\le x$,
\[
I-s\eta\ \ge\ (1-\lambda)z-(\lambda+\eta)x\ \ge\
z\bigl((b-1)-\tfrac34(\lb5-b)\bigr)>0,
\]
because $7b>4+3\lb5$, i.e.\ $3^7=2187>2000=2^4 5^3$. If $4x>3z$ then
\[
I-(z-x)\ \ge\ (1-\lambda)x-\lambda z\ >\ x\bigl((b-1)-\tfrac43\lambda\bigr)\ \ge 0,
\]
because $7b\ge11$, i.e.\ $3^7=2187>2048=2^{11}$. The case $y<z$ is symmetric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:second}]
\emph{Attainment.} By Lemma~\ref{lem:mst}(ii), $T$ contains an edge of length
$s$; raising its width in $\Jset(T,T)$ from $4$ to $5$ gives a feasible list
(Lemma~\ref{lem:cert}) of price $2L+s\eta$. For (G2), $\Jset(T,T-i+f)$ has price
$2L+d_f-d_i$. For (G3) with $\Pth_T(f)\supseteq\{i,i'\}$, $d_i=d_{i'}=d_f$, let
$g$ be the third edge of $T$; the list $\omega(T,g,f)$ is feasible by
Lemma~\ref{lem:small}(c) and has price $2L+d_f\tau$ by \eqref{eq:price72}. All
these prices exceed $2L$.

\emph{Lower bound.} Let $w$ be feasible with $c(w)>2L$ and $P=\prod w_e$. If
$P\ge80$, \eqref{eq:productbound} gives $c(w)\ge2L+s\eta$. If $P=64$, use
Lemma~\ref{lem:ex64}. If $P=72$ with four active edges, combine
\eqref{eq:72lower} with Lemma~\ref{lem:ties}. If $P=72$ with five active edges
$3,3,2,2,2$, delete a longest active edge $e$; the remaining four edges form a
connected spanning subgraph. Put $4$ on its pendant edge if it has one (on any
edge otherwise), keep or create two $3$'s retaining the existing ternary entries
that were not given the $4$, and put $2$ on the last edge. Every width weakly
increases, the total number of added bits is $\lb w_e$, and each added bit sits
on an edge of length $\le d_e$; by Lemma~\ref{lem:small}(c) the new four-edge
list $w'$ is feasible, and $c(w')\le c(w)$. Finally $P\notin\{65,\dots,79\}$ by
Lemma~\ref{lem:small}(a). Hence $c(w)\ge2L+\min G(T)$, and with attainment,
$c_2=2L+\min G(T)$. The bound $\eta<1/3$ is $5^3<2^7$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lists}]
Lists with $P\ge81$ cost at least $2L+s\lb(81/64)>2L+s\eta\ge c_2$, so $P\in\{64,72,80\}$.

(a) A product-$64$ list at $c_2$ is $\Jset(X,Y)$ with $\len X+\len Y=2L+\delta$.
No tree has length strictly between $L$ and $L+\delta$, since overlaying it with a
minimum tree would give a price strictly between $c_1$ and $c_2$. Hence one of
$X,Y$ is in $\cS$ and the other in $\cU$. The converse is clear.

(b) Let $w$ be a four-edge product-$72$ list at $c_2$. In \eqref{eq:72lower} the
middle term is $\ge\delta$ by Lemma~\ref{lem:ties}, so $\len(U)=L$, i.e.\
$U\in\cS$. Since the formula of Theorem~\ref{thm:second} holds for every minimum tree,
$\min G(U)=\delta$, so Lemma~\ref{lem:ties} applies to $U$ in place of $T$.
Apply \eqref{eq:price72} and Lemma~\ref{lem:ties} with $T:=U$,
$f:=z$, $g:=k$: equality forces both ternary edges to have length $d_z$ and
$\delta=d_z\tau$. Conversely such $\omega(T,g,f)$ is feasible of price
$2L+d_f\tau$.

(c) Let $w$ be a five-edge product-$72$ list at $c_2$ and $w'$ the list
constructed in the proof of Theorem~\ref{thm:second}. Then $c_2\le c(w')\le
c(w)=c_2$, so $w'$ is a winner of type (b) and every strict increase happened on
an edge of length $d_e$. The edge $k$ receiving the $4$ increased, so $d_k=d_e$.
If nothing else increased, then $w_e=2$, the old width on $k$ was $2$, and $w$
is the split of $w'$ on $(k,e)$. Otherwise some ternary entry of $w'$ also
increased and has length $d_e$; together with the equalities in (b), all five
active edges of $w$ have the same length. In that case $w$ is still a split of
a type-(b) winner: if the edge $AB$ opposite the missing edge $CD$ is binary,
delete it and give $4$ to another binary edge (the support becomes a $4$-cycle);
if $AB$ is ternary, at most one outer edge is ternary, so some outer vertex has
two binary edges, and we delete one and give $4$ to the other, which is then a
pendant edge. The resulting list has the same price (all lengths are equal) and
is feasible by Lemma~\ref{lem:small}(c). Conversely, a split of a type-(b)
winner with $d_e=d_g$ is feasible (Lemma~\ref{lem:small}(c)) and has the same
price.

(d) If $P=80$ then $c(w)\ge2L+s\eta\ge c_2$ forces $\delta=s\eta$ and equality in
\eqref{eq:productbound}. Lower the $5$, on edge $e$, to $4$ (Lemma~\ref{lem:small}(d)):
the result $w^-$ is feasible of product $64$ with
$2L\le c(w^-)=c(w)-d_e\eta\le2L+s\eta-s\eta$, so $w^-$ is optimal and $d_e=s$.
Conversely raising a $4$ on an edge of length $s$ in an optimal list costs
exactly $s\eta$.
\end{proof}

\section{Structure lemmas for counting}\label{sec:structure}

Let $\cU=\{U\in\cT:\len(U)=L+\delta\}$, and let $F$ be the set of edges of length
$s$ if $\delta=s\eta$, and $F=\varnothing$ otherwise. Write
$\bigcap\cS=\bigcap_{T\in\cS}T$ and $\bigcup\cS=\bigcup_{T\in\cS}T$.

\begin{lemma}\label{lem:Fcap}
\evP\ $F\subseteq\bigcap\cS$. Hence $z=n|F|$.
\end{lemma}
\begin{proof}
If $g\in F$ and $g\notin T\in\cS$, then $\Pth_T(g)$ has at least two edges, all
of length $s$ by Lemma~\ref{lem:mst}(i); so $s\tau\in G(T)$ and
$\delta\le s\tau<s\eta$, contradicting $g\in F$. Thus every optimal list
$\Jset(T,U)$, $T,U\in\cS$, has width $4$ on every edge of $F$. By
Theorem~\ref{thm:lists}(d) the product-$80$ winners are the lists obtained by
raising one such $4$ to $5$; the position of the $5$ recovers the edge and
lowering it recovers the optimal list, so these $n|F|$ lists are distinct.
\end{proof}

\begin{lemma}\label{lem:x}
\evP\ $x=|\Jset(\cS,\cU)|$. Every $U\in\cU$ satisfies $|U\cap T|=2$ for some
$T\in\cS$.
\end{lemma}
\begin{proof}
The first statement is Theorem~\ref{thm:lists}(a). For the second, apply
Lemma~\ref{lem:mst}(iii) to $U$: it gives $U'=U-f+i$ with
$\len(U')<\len(U)$; since no tree length lies in $(L,L+\delta)$, $U'\in\cS$.
\end{proof}

\begin{lemma}[Factorization tests]\label{lem:tests}
\evP\ Let $\mathcal X\subseteq\cT$ contain $\cS\cup\cU$ (for instance
$\mathcal X=\cT$). Then
\begin{enumerate}[label=(\roman*)]
\item $\Jset(\cS,\cS)\cap\Jset(\mathcal X\setminus\cS,\mathcal X)=\varnothing$;
\item $\Jset(\cS,\cU)\cap\bigl(\Jset(\mathcal X\setminus\cS,\mathcal X\setminus\cS)\cup\Jset(\cS,\mathcal X\setminus(\cS\cup\cU))\bigr)=\varnothing$;
\item if $F\neq\varnothing$, then for all $v\in\cU$, $g\in F\setminus v$ and
$i\in v$ with $v-i+g\in\cT$: $v-i+g\in\cU$ if $i\in F$, $v-i+g\in\cS$ if
$i\notin F$, and $i$ is not the added edge $f$ of any triple $(T,g',f)$ with
$T\in\cS$ and $T-j+f\in\cS$ for both $j\in T-g'$.
\end{enumerate}
\end{lemma}
\begin{proof}
The price of a list does not depend on the factorization. (i) A factorization
with a factor outside $\cS$ has price $>2L$. (ii) If both factors lie outside
$\cS$, both have length $\ge L+\delta$ (no tree length lies in $(L,L+\delta)$),
so the price is $\ge2L+2\delta$; a factorization $\Jset(T,Y)$ with $T\in\cS$ has
price $2L+\delta$ only if $Y\in\cU$. (iii) The tree $v-i+g$ has length
$L+\delta-d_i+s$. If $i\in F$ this is $L+\delta$. If $i\notin F$ it is $<L+\delta$,
hence $=L$. In either case $d_i\le s+\delta<\tfrac43s$. If $i$ were the added
edge of such a triple, the corresponding list $\omega(T,g',i)$ would be feasible
with price $2L+d_i\tau$ (its two ternary edges have length $d_i$), so
$\delta\le d_i\tau<\tfrac43 s\tau<s\eta$, using $4\tau<3\eta$, i.e.\
$3^8=6561<8000=2^65^3$; this contradicts $\delta=s\eta$.
\end{proof}

\begin{lemma}[Splits]\label{lem:splits}
\evP\ Let $\omega(T,g,f)$ be a winner of type (b) in Theorem~\ref{thm:lists}, and
let $e\notin T\cup\{f\}$ with $d_e=d_g$. If the split of $\omega(T,g,f)$ onto $e$
wins, then $g\notin\bigcap\cS$ and $e\in\bigcup\cS$.
\end{lemma}
\begin{proof}
We have $d_e=d_g$ and $d_f=d_i$ for both $i\in T-g$. If $T-g+e\in\cT$, it has
length $L$, lies in $\cS$, contains $e$ and omits $g$. Otherwise $g\notin
\Pth_T(e)$, so $\Pth_T(e)$ contains some $i\in T-g$, and $T-i+e\in\cT$. If the
cycle of $T+f$ were a triangle, $g$ would be pendant and the edge $e$ (one of
the two edges at the leaf other than $g$) would have $g\in\Pth_T(e)$; so the
cycle of $T+f$ is a $4$-cycle and $T-g+f\in\cT$. Now
$d_g\le d_f=d_i\le d_e=d_g$ by Lemma~\ref{lem:mst}(i), so $T-g+f\in\cS$ omits
$g$ and $T-i+e\in\cS$ contains $e$.
\end{proof}

\begin{definition}[Availability]
An edge is \emph{available} if it lies in some spanning tree of length $\le
L+s/3$. Since $\delta<s/3$, every tree in $\cS\cup\cU$ uses only available
edges.
\end{definition}

\begin{lemma}[Missing edge]\label{lem:missing}
\evP\ \evL\ For four distinct points in the plane, some edge lies in no minimum
spanning tree. In particular $m\le8$.
\end{lemma}
\begin{proof}
Let $AB$ be a shortest edge and suppose every edge lies in some minimum tree.
Then in every triangle the longest side is attained at least twice (a uniquely
longest side of a cycle lies in no minimum tree). In $ABC$ this forces
$AC=BC$, and similarly $AD=BD$. Put $A,B=(\mp s/2,0)$, $C=(0,y)$, $D=(0,v)$; then
$|y|,|v|\ge\sqrt3 s/2$ and $y\ne v$. If $y,v$ have the same sign, the larger of
$AC,AD$ is strictly longer than the other and than $CD=|y-v|$; if they have
opposite signs, $CD=|y|+|v|$ is strictly longer than $AC$ and $AD$. Either way
$ACD$ has a uniquely longest side. There are $8$ trees avoiding a given edge.
\end{proof}

\begin{lemma}[Gram]\label{lem:gram}
\evP\ Two placements of four labelled points in $\R^2$ with proportional
corresponding distances are similar by a similarity of the plane (possibly
orientation reversing).
\end{lemma}
\begin{proof}
After scaling, the squared distances determine the Gram matrix of the vectors
from point $1$ to the others by polarization; equal Gram matrices give a linear
isometry between their spans, which extends to $\R^2$.
\end{proof}

\begin{proposition}[Pairs $(m,n)$]\label{prop:mn}
\evC\ \evL\ The pair $(m,n)$ takes exactly the eight values listed in
Theorem~\ref{thm:joint}.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:missing} relabel so that $12$ lies in no minimum tree, and let
$\cV$ be the eight trees avoiding $12$. Then $\cS\subseteq\cV$ is nonempty and,
by Lemma~\ref{lem:tests}(i) with $\mathcal X=\cT$ (lists in $\Jset(\cS,\cS)$
have width $1$ on $12$, so any factor lies in $\cV$),
\begin{equation}\label{eq:closed}
\Jset(\cS,\cS)\cap\Jset(\cV\setminus\cS,\cV)=\varnothing.
\end{equation}
Exhaustive enumeration of the $255$ nonempty subsets of $\cV$ shows that exactly
$51$ satisfy \eqref{eq:closed}, and their values of $(|\cS|,|\Jset(\cS,\cS)|)$
are $(1,1)$ [8 subsets], $(2,3)$ [18], $(3,6)$ [12], $(4,9)$ [5], $(4,10)$ [1],
$(5,14)$ [4], $(6,18)$ [2], $(8,31)$ [1]. Each pair is attained by
the placement in Table~\ref{tab:mn}, as checked by comparing the $16$ tree
lengths exactly (squared lengths are integers after the stated scaling).
\end{proof}

\begin{table}[ht]
\centering
\caption{Witnesses for the eight pairs $(m,n)$; multiply every second
coordinate by $\sqrt{k}$.}\label{tab:mn}
\begin{tabular}{rrrl}
\toprule
$m$ & $n$ & $k$ & points $1,2,3,4$\\
\midrule
1&1&1&$(0,0),(1,0),(2,1),(4,0)$\\
2&3&1&$(0,0),(1,0),(1,2),(0,2)$\\
3&6&3&$(-1,0),(1,0),(0,1),(-3,0)$\\
4&9&1&$(-1,0),(1,0),(0,2),(0,-2)$\\
4&10&1&$(0,0),(1,0),(1,1),(0,1)$\\
5&14&3&$(11,-5),(14,0),(0,0),(7,7)$\\
6&18&3&$(-1,0),(1,0),(0,1),(0,-2)$\\
8&31&3&$(-1,0),(1,0),(0,1),(0,-1)$\\
\bottomrule
\end{tabular}
\end{table}

\section{When every edge is available}\label{sec:caseB}

\begin{lemma}\label{lem:availbound}
\evP\ If $e$ is available and $\pi$ is any path between the endpoints of $e$
not using $e$, then $d_e\le\max_{j\in\pi}d_j+s/3$.
\end{lemma}
\begin{proof}
Let $\len(T)\le L+s/3$ with $e\in T$. Some $j\in\pi$ joins the two components of
$T-e$, and $L\le\len(T-e+j)=\len(T)-d_e+d_j$.
\end{proof}

\begin{lemma}[Spread inequality]\label{lem:spread}
\evP\ \evL\ Let $A,B,C,D$ be points of $\R^2$ with $s'=|AB|\le|CD|=q$, and let
$h,H$ be the minimum and maximum of the four cross distances
$|AC|,|BC|,|AD|,|BD|$. If $q\le h$, then $H^2-h^2\ge s'q$, with equality exactly
when $AB\parallel CD$ and the midpoints of $AB$ and $CD$ have the same
orthogonal projection onto the line $CD$.
\end{lemma}
\begin{proof}
Put $C,D=(\pm q/2,0)$, $A=(x,y)$, $B=(u,v)$, $W=H^2-h^2$, and suppose $W\le s'q$.
The two squared distances from $A$ to $C,D$ differ by $2q|x|$, so $|x|\le s'/2$,
and likewise $|u|\le s'/2$. The nearer of $C,D$ is at horizontal distance at most
$q/2$ from $A$, and at distance $\ge h\ge q$, so $|y|\ge\frac{\sqrt3}{2}q\ge
\frac34q$; likewise for $v$. Since $|v-y|\le s'\le q$, $y$ and $v$ have the same
sign and $|v+y|\ge\frac32q$. Let $X=|u-x|$, $Y=|v-y|$, so $X^2+Y^2=s'^2$ and
$|u+x|+X\le s'$. Comparing the squared distances from $A$ and $B$ to the same
point of $\{C,D\}$, chosen according to the signs, gives
$\bigl||B|^2-|A|^2\bigr|+qX\le W$. Writing
$|B|^2-|A|^2=(u-x)(u+x)+(v-y)(v+y)$,
\[
\tfrac32qY\le W-qX+X(s'-X)\le(q+X)(s'-X).
\]
The right side is at most $s'q$ (as $q\ge s'$) and at most $2q(s'-X)$ (as $X\le
s'\le q$). Multiplying, $\frac94Y^2\le2s'(s'-X)$; with $Y^2=(s'-X)(s'+X)$ this is
impossible unless $X=s'$. Then $Y=0$, $u=-x$ and $W=s'q$. Conversely, such
parallel centred segments have $W=s'q$ by direct computation.
\end{proof}

\begin{proposition}[Four bridges]\label{prop:caseB}
\evP\ \evL\ Suppose every edge is available. Label so that $12$ is a shortest
edge. Then every tree of length $<L+s/3$ contains both $12$ and $34$. Hence
$\cS\cup\cU$ is contained in the four ``bridge trees'' $\{12,34,e\}$ with $e$ a
cross edge, $1\le m\le3$, $y=0$, $|F|\le2$, $x=m|\cU|$ with $|\cU|\le4-m$, and
$z=n|F|$. In particular $r\le15$.
\end{proposition}
\begin{proof}
Write $A,B=1,2$, $C,D=3,4$, $a,b,c,d$ for $|AC|,|BC|,|AD|,|BD|$, $q=|CD|$, $h,H$
for the minimum and maximum of $a,b,c,d$, and
$J=\max(\min(a,b),\min(c,d))$. Lemma~\ref{lem:availbound}, applied with the paths
$A\!-\!B\!-\!C$, $C\!-\!X\!-\!(Y)\!-\!D$ through the nearest cross edges, and
$A\!-\!X\!-\!Y\!-\!C$ through a cross edge of length $h$, gives
\begin{equation}\label{eq:avail}
|a-b|,|c-d|\le s/3,\qquad q\le J+s/3,\qquad H\le\max(q,h)+s/3.
\end{equation}

\emph{Step 1: $q<h$.} Use coordinates with $A,B=(\mp s/2,0)$, $C=(x,y)$,
$D=(u,v)$, and radii $p=|C|\le R=|D|$ (interchange $C,D$ if necessary). By
Apollonius, $p^2=\frac{a^2+b^2}2-\frac{s^2}4\ge\frac34s^2$, so $p\ge\frac67s$.
Moreover $(a+b)^2\le 4p^2+s^2\le\frac{16}3p^2$, so $a+b\le\frac{12}5p$, and
$2s|x|=|a-b|(a+b)$ gives $|x|\le\frac25p$; thus $|y|\ge\frac9{10}p$ and, from
$(p-|y|)(p+|y|)=x^2$, $|y|\ge p-\frac29|x|$. Also
$\min(a,b)^2\le p^2+s^2/4\le(p+s/6)^2$. The same bounds hold for $D$ with $R$.

If $yv<0$ then $xu+yv\le\frac4{25}pR-\frac{81}{100}pR=-\frac{13}{20}pR$, so
$q^2=p^2+R^2-2(xu+yv)>(R+s/2)^2$, and $q>R+s/2\ge J+s/3$ (as $J\le R+s/6$),
contradicting \eqref{eq:avail}. If $yv\ge0$ then $xu+yv\ge\frac9{10}pR-\frac35p|u|$.
Let $D_+=\max(c,d)$, so $D_+^2=R^2+s^2/4+s|u|$. Using $p\le R$, $p\ge\frac67s$ and
$|u|\le\frac25R$,
\[
D_+^2-q^2\ \ge\ \tfrac{s^2}4+s|u|+p\bigl(\tfrac45R-\tfrac65|u|\bigr)
\ \ge\ \tfrac{s^2}4+\tfrac{118}{175}sR\ >\ \tfrac{s^2}4+\tfrac23sR .
\]
We claim $D_+>q+s/3$. Otherwise $t:=D_+-q\le s/3$, and $t>0$ because
$D_+^2>q^2$; then, since $D_+\le R+s/2$,
$D_+^2-q^2=t(2D_+-t)\le t(2R+s-t)\le\frac s3(2R+\frac23s)=\frac23sR+\frac29s^2$,
which is smaller than the lower bound. Hence $H\ge D_+>q+s/3$, and
\eqref{eq:avail} gives $\max(q,h)>q$, i.e.\ $h>q$.

\emph{Step 2.} Now $s\le q<h$, and Lemma~\ref{lem:spread} gives $H^2-h^2\ge sq$,
while $H\le h+s/3$ by \eqref{eq:avail}. Hence $sq\le\frac23hs+\frac{s^2}9$, so
$h\ge\frac32q-\frac s6\ge q+\frac s3$. If a tree omits $34$, inserting $34$ and
removing a cross edge on the resulting cycle saves at least $h-q\ge s/3$; if it
omits $12$, the saving is at least $h-s\ge s/3$. So every tree of length
$<L+s/3$, in particular every tree of $\cS\cup\cU$, is a bridge tree.

\emph{Step 3.} By Lemma~\ref{lem:missing}, not all four bridge trees are minimum,
so $m\le3$. A type-(b) winner $\omega(T,g,f)$ needs $T-j+f\in\cS$ for both
$j\in T-g$, but $T-g$ contains $12$ or $34$ and $T-j+f$ would miss it; so $y=0$
and there are no splits. Every edge of $F$ lies in $\bigcap\cS$
(Lemma~\ref{lem:Fcap}); if $m\ge2$ then $\bigcap\cS=\{12,34\}$, and if $m=1$
the bridge has length $\ge h>s$; so $F\subseteq\{12,34\}$. Finally two bridge
trees from the disjoint sets $\cS,\cU$ are recovered from their overlay (which
records the two bridges), so $x=|\Jset(\cS,\cU)|=m|\cU|$. Thus $r=m|\cU|+n|F|\le
\max(3+2,\,2\cdot2+3\cdot2,\,3+6\cdot2)=15$.
\end{proof}

\begin{corollary}\label{cor:caseB}
\evP\ In the all-available case, $(m,n,x,y,z)$ lies in the set of $24$ tuples
\[
\Bigl\{\bigl(m,\tbinom{m+1}2,\,mu,\,0,\,\tbinom{m+1}2f\bigr):\ 1\le m\le3,\ 0\le u\le4-m,\ 0\le f\le2,\ (u,f)\ne(0,0)\Bigr\}.
\]
Their triples are $(1,1,r)$ with $1\le r\le5$, $(2,3,r)$ with
$r\in\{2,3,4,5,6,7,8,10\}$, and $(3,6,r)$ with $r\in\{3,6,9,12,15\}$.
\end{corollary}

\section{The finite reduction when an edge is unavailable}\label{sec:caseA}

Suppose some edge is unavailable, and relabel so that it is $12$. Let $\cV$ be
the eight spanning trees avoiding $12$; then $\cS,\cU\subseteq\cV$, and every
optimal or product-$64$ second-price list has width $1$ on $12$, so all of their
factorizations use trees from $\cV$.

\begin{definition}[Combinatorial data]\label{def:data}
For nonempty $\mathcal S\subseteq\cV$ define:
\begin{itemize}
\item $\mathcal S$ is \emph{closed} if \eqref{eq:closed} holds;
\item $\cA(\mathcal S)=\{U\in\cV\setminus\mathcal S:\ |U\cap T|=2\text{ for some }T\in\mathcal S\}$;
\item $\Mk(\mathcal S)$ is the set of \emph{marks} $(T,g,f)$ with $T\in\mathcal
S$, $g\in T$, $f\in\E\setminus(T\cup\{12\})$, and $T-j+f\in\mathcal S$ for both
$j\in T-g$;
\item a \emph{retained split} of a mark $(T,g,f)$ is the list obtained from
$\omega(T,g,f)$ by replacing the $4$ on $g$ by $2$ and putting $2$ on some
$e\in\bigcup\mathcal S\setminus(T\cup\{f\})$, provided
$g\notin\bigcap\mathcal S$;
\item $K(\mathcal S)$ is the number of distinct lists among all $\omega(T,g,f)$,
$(T,g,f)\in\Mk(\mathcal S)$, and all retained splits;
\item edges $i,j$ are \emph{linked} if $i=j$ or some $T\in\mathcal S$ has
$i\in T$, $j\notin T$, $T-i+j\in\mathcal S$;
\item for $\mathcal U\subseteq\cA(\mathcal S)$, \emph{test (T1)} is condition
(ii) of Lemma~\ref{lem:tests} with $\mathcal X=\cV$; for $F\subseteq\bigcap
\mathcal S$, \emph{test (T2)} is condition (iii) of Lemma~\ref{lem:tests}
(vacuous for $F=\varnothing$), the mark condition being read in
$\Mk(\mathcal S)$.
\end{itemize}
\end{definition}

\begin{proposition}[Reduction]\label{prop:reduction}
\evP\ In the unavailable case, with $12$ unavailable: $\cS$ is closed;
$\cU\subseteq\cA(\cS)$ passes (T1); $F\subseteq\bigcap\cS$ passes (T2); and,
provided the link assertions of Computational
Proposition~\ref{cprop:enum}\textup{(b)} hold for $\cS$,
\[
(x,y,z)=\bigl(|\Jset(\cS,\cU)|,\ h,\ |\Jset(\cS,\cS)|\,|F|\bigr)\qquad\text{with }h\in\{0,K(\cS)\}.
\]
\end{proposition}
\begin{proof}
Closure, (T1) and (T2) are Lemmas~\ref{lem:tests} and \ref{lem:x}; $x$ and $z$
are Lemmas~\ref{lem:x} and \ref{lem:Fcap}. Linked edges have equal length. By
Theorem~\ref{thm:lists}(b) every four-edge product-$72$ winner is $\omega(T,g,f)$
for a mark (note $f\ne12$, since otherwise $T-j+12\in\cS$). By
Theorem~\ref{thm:lists}(c) and Lemma~\ref{lem:splits}, every five-edge winner is
a retained split. Conversely, if the marked additions are pairwise linked, all
marks have the same increment $d_f\tau$, so either all $\omega(T,g,f)$ win or
none does; if moreover $g$ and $e$ are linked in every retained split, then
$d_e=d_g$ and every retained split has the price of its mark. Hence $y\in\{0,K(\cS)\}$.
\end{proof}

\begin{finiteprop}[Exhaustive enumeration]\label{cprop:enum}
\evC\ \evL\ Enumerate all nonempty closed $\mathcal S\subseteq\cV$, all
$\mathcal U\subseteq\cA(\mathcal S)$ passing (T1), all
$F\subseteq\bigcap\mathcal S$ passing (T2), and $h\in\{0,K(\mathcal S)\}$.
Then:
\begin{enumerate}[label=(\alph*)]
\item There are exactly $51$ closed $\mathcal S$; they give $1{,}289$ pairs
$(\mathcal S,\mathcal U)$ with $\mathcal U\subseteq\cA(\mathcal S)$, of which
$435$ pass (T1), and $1{,}083$ triples $(\mathcal S,\mathcal U,F)$ pass (T2).
The row-by-row statistics are given in Table~\ref{tab:enum}.
\item For every closed $\mathcal S$, any two marked additions are linked, and in
every retained split the edges $g,e$ are linked.
\item The set of tuples $\bigl(|\mathcal S|,|\Jset(\mathcal S,\mathcal S)|,
|\Jset(\mathcal S,\mathcal U)|,h,|\Jset(\mathcal S,\mathcal S)||F|\bigr)$ with
positive sum of the last three entries has exactly $78$ elements, namely
Table~\ref{tab:refined} without $(3,6,3,0,6)$ and $(3,6,3,0,12)$. Its projection
to $(m,n,x+y+z)$ consists of the $49$ triples of Table~\ref{tab:joint} other than
$(3,6,15)$.
\item Exactly $23$ of the enumerated quadruples $(\mathcal S,\mathcal U,F,h)$
have $x+y+z\ge16$. For each of them the linear system of
Section~\ref{subsec:highlin} has rank $7$, its solution has all five lengths
positive, and some $v\in\mathcal S$ and $i\in v$ with $v-i+12\in\cT$ satisfy
$d_i+s/3\ge\max_{e\ne12}d_e$.
\item For each of the $23$ quadruples of (d), $F\ne\varnothing$ or $h>0$ (so the
normalization of Section~\ref{subsec:highlin} is available). After the endpoint
swaps $1\leftrightarrow2$ and $3\leftrightarrow4$ and scaling to $s=1$, the $23$
solution vectors $(d_{23},d_{34},d_{13},d_{24},d_{14})$ are exactly the ten
five-vectors of Table~\ref{tab:ten}.
\end{enumerate}
The Lean development states the classification that (d) and (e) feed into
(\texttt{ten\_shapes}, \texttt{HighEquivalence}); the facts (d) and (e) are
checked by the source script, by the re-implementation for this paper, and
inside the Lean proof through the records of \texttt{HighRoster} and
\texttt{HighSolve*}.
\end{finiteprop}

\begin{table}[ht]
\centering
\caption{Enumeration statistics in the unavailable case.}\label{tab:enum}
\begin{tabular}{lrrrrl}
\toprule
$(m,n)$ & closed $\mathcal S$ & $(\mathcal S,\mathcal U)$ & after (T1) & after (T2) & $K(\mathcal S)$\\
\midrule
$(1,1)$&8&192&192&528&0\\
$(2,3)$&18&640&160&408&0\\
$(3,6)$&12&320&48&88&0 or 3\\
$(4,9)$&5&80&20&40&0\\
$(4,10)$&1&16&2&2&12\\
$(5,14)$&4&32&8&12&6\\
$(6,18)$&2&8&4&4&9\\
$(8,31)$&1&1&1&1&34\\
\midrule
total&51&1{,}289&435&1{,}083&\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[What the computer does]
The enumeration manipulates only subsets of a fixed $6$-element edge set: the
$16$ spanning trees of $K_4$, the $2^8$ subsets of $\cV$, the overlays
$\Jset(T,U)$ as $6$-tuples in $\{1,2,4\}^6$, and set intersections. No real
numbers enter. The search space is small (at most $2^8$ pools, $2^{\le 8}$
choices of $\mathcal U$ and $2^{\le3}$ choices of $F$ per pool) and the search is
exhaustive. The source records contain a Python implementation
(\texttt{checks/joint\_spectrum.py}) and a Lean formalization that proves the
final classifications obtained from these finite
statements (see Section~\ref{sec:repro}). A separate re-implementation written
for this paper (same algorithm, independent code) obtained identical numbers in
(a)--(d). The intermediate counts in (a)--(d) are outputs of these programs; the
Lean development proves the final classifications, not these intermediate numbers.
\end{remark}

\begin{proof}[Proof of the upper bounds in Theorems~\ref{thm:joint} and \ref{thm:refined}]
If every edge is available, Corollary~\ref{cor:caseB} applies; otherwise
Proposition~\ref{prop:reduction} and Computational
Proposition~\ref{cprop:enum}(b),(c) apply. The union of the two sets of tuples
is exactly Table~\ref{tab:refined} ($78+2=80$ tuples), and the union of the
triples is Table~\ref{tab:joint} ($49+1=50$ triples).
\end{proof}

\section{Realizations}\label{sec:realize}

All realizations use the same construction. Given five positive lengths
$(d_{23},d_{34},d_{13},d_{24},d_{14})=(\beta_1,c,p,q,\zeta)$, put
\[
X_1=\frac{p^2+c^2-\zeta^2}{2c},\qquad X_2=\frac{\beta_1^2+c^2-q^2}{2c},
\]
and place the sites at
$1=(X_1,\sqrt{p^2-X_1^2})$, $2=(X_2,-\sqrt{\beta_1^2-X_2^2})$, $3=(0,0)$,
$4=(c,0)$, i.e.\ $1$ and $2$ on opposite sides of the line $34$. The sixth
distance $d_{12}$ is then determined. We use the abbreviations
\[
\alpha=1+\eta,\ \ \beta=1+2\eta,\ \ \gamma=\tfrac32+\eta,\ \ \theta=1+\tau,\ \
\kappa=\tfrac54+\tau,\ \ \varphi=\tfrac1{1-\tau},\ \ \omega=\tfrac\eta\tau,\ \
\mu=\tfrac{2-\eta^2}{2\eta}.
\]
Numerically $\alpha\approx1.3219$, $\beta\approx1.6439$, $\gamma\approx1.8219$,
$\theta\approx1.1699$, $\kappa\approx1.4199$, $\varphi\approx1.2047$,
$\omega\approx1.8945$, $\mu\approx2.9453$.

\begin{proposition}\label{prop:realize}
\evC\ \evL\ Each row of Tables~\ref{tab:real50} and \ref{tab:real30}, and the
configuration of Example~\ref{ex:bridge}, realizes the stated tuple
$(m,n,x,y,z)$. Together they realize all $80$ tuples of
Table~\ref{tab:refined} and hence all $50$ triples of Table~\ref{tab:joint}.
\end{proposition}

\begin{proof}[Method of verification]
By \eqref{eq:productbound}, only feasible lists with product $\le80$ can attain
$c_1$ or $c_2$, and these have all widths $\le5$; there are exactly $419$ of
them ($101$, $132$ and $186$ of products $64,72,80$). For each configuration the
source records compare the prices of all $419$ lists. Required equalities follow
from the identities $\lb3=(3+\tau)/2$, $\lb5=2+\eta$, $\varphi\tau=\varphi-1$,
$\omega\tau=\eta$, $\mu\eta=1-\eta^2/2$ and, for $\mu$,
$\mu^2+2=(\mu+\eta)^2$; all other comparisons are strict, and are certified by
exact rational interval enclosures of $\eta,\tau$, of the square roots and of
the sixth distance (source: \texttt{checks/joint\_spectrum.py},
\texttt{checks/product\_spectrum.py}, $20{,}950$ and $33{,}520$ list prices
respectively). Independently, the source Lean development certifies the same
rows by comparing the $16$ tree lengths with the thresholds of
Theorem~\ref{thm:second}. For this paper all $80$ tuples were re-evaluated by
$80$-digit floating-point computation over the $419$ lists, finding agreement
and no near-ties below $10^{-6}$ other than the designed equalities; this is a
cross-check, not a proof.
\end{proof}

\begin{center}
\begin{longtable}{lll}
\caption{One realization of each of the $50$ triples. Lengths are
$(d_{23},d_{34},d_{13},d_{24},d_{14})$ with $s=1$; the last column is $(x,y,z)$ for
this realization.}\label{tab:real50}\\
\toprule
$(m,n,r)$ & five lengths & $(x,y,z)$\\
\midrule
\endfirsthead
\toprule
$(m,n,r)$ & five lengths & $(x,y,z)$\\
\midrule
\endhead
$(1,1,1)$&$1,1,\frac54,\frac32,\frac32$&$(1,0,0)$\\
$(1,1,2)$&$1,1,1,\frac54,\frac32$&$(2,0,0)$\\
$(1,1,3)$&$1,1,1,\frac32,\frac32$&$(0,0,3)$\\
$(1,1,4)$&$1,1,1,\frac54,\frac54$&$(4,0,0)$\\
$(1,1,5)$&$1,\frac54,1,1,\frac54$&$(5,0,0)$\\
$(1,1,6)$&$1,\frac32,1,1,\alpha$&$(3,0,3)$\\
$(1,1,7)$&$1,1,1,\alpha,\alpha$&$(4,0,3)$\\
$(1,1,8)$&$1,\alpha,1,1,\alpha$&$(5,0,3)$\\
$(2,3,2)$&$1,\frac32,1,\frac32,\frac74$&$(2,0,0)$\\
$(2,3,3)$&$\frac32,1,\frac32,\frac32,2$&$(0,0,3)$\\
$(2,3,4)$&$1,\frac54,1,\frac54,\frac32$&$(4,0,0)$\\
$(2,3,5)$&$1,\frac54,\frac32,\frac32,\frac32$&$(5,0,0)$\\
$(2,3,6)$&$1,1,\frac32,\frac32,\frac32$&$(0,0,6)$\\
$(2,3,7)$&$1,\frac54,\frac32,\frac54,\frac54$&$(7,0,0)$\\
$(2,3,8)$&$1,1,\frac54,\frac54,\frac54$&$(8,0,0)$\\
$(2,3,10)$&$1,\frac54,\frac54,1,\frac54$&$(10,0,0)$\\
$(2,3,12)$&$1,1,\frac32,\alpha,\frac32$&$(6,0,6)$\\
$(2,3,14)$&$1,1,\alpha,\alpha,\alpha$&$(8,0,6)$\\
$(2,3,16)$&$1,\alpha,\alpha,1,\alpha$&$(10,0,6)$\\
$(3,6,3)$&$1,1,1,1,\frac32$&$(0,3,0)$\\
$(3,6,5)$&$1,\frac32,\frac32,\frac74,\frac32$&$(5,0,0)$\\
$(3,6,6)$&$1,1,\frac75,1,\frac32$&$(6,0,0)$\\
$(3,6,8)$&$1,\frac75,\frac65,\frac65,\frac65$&$(8,0,0)$\\
$(3,6,9)$&$\kappa,1,1,\frac54,1$&$(6,3,0)$\\
$(3,6,10)$&$1,\frac54,1,\frac54,\frac54$&$(10,0,0)$\\
$(3,6,11)$&$1,1,1,1,\frac{11}{10}$&$(11,0,0)$\\
$(3,6,12)$&$1,\frac32,1,\frac32,\frac32$&$(0,0,12)$\\
$(3,6,14)$&$1,1,1,1,\theta$&$(11,3,0)$\\
$(3,6,15)$&$\mu,\mu,1,1,\mu$&$(3,0,12)$\\
$(3,6,22)$&$1,\alpha,1,\alpha,\alpha$&$(10,0,12)$\\
$(4,9,4)$&$\frac74,\frac32,1,\frac74,\frac32$&$(4,0,0)$\\
$(4,9,6)$&$\frac54,1,\frac32,\frac54,\frac32$&$(6,0,0)$\\
$(4,9,9)$&$\frac32,1,\frac32,\frac32,\frac32$&$(0,0,9)$\\
$(4,9,10)$&$1,\frac54,\frac32,\frac54,\frac32$&$(10,0,0)$\\
$(4,9,12)$&$\frac54,1,\frac54,\frac54,\frac54$&$(12,0,0)$\\
$(4,9,13)$&$1,\frac32,\gamma,\frac32,\gamma$&$(4,0,9)$\\
$(4,9,15)$&$\alpha,1,\frac32,\alpha,\frac32$&$(6,0,9)$\\
$(4,9,19)$&$1,\alpha,\beta,\alpha,\beta$&$(10,0,9)$\\
$(4,9,21)$&$\alpha,1,\alpha,\alpha,\alpha$&$(12,0,9)$\\
$(4,10,12)$&$1,\frac54,1,1,1$&$(0,12,0)$\\
$(4,10,24)$&$1,\theta,1,1,1$&$(12,12,0)$\\
$(5,14,6)$&$1,\frac32,\frac32,\frac32,\frac32$&$(0,6,0)$\\
$(5,14,11)$&$1,\theta,\theta,\theta,\theta$&$(11,0,0)$\\
$(5,14,14)$&$1,2,2,2,2$&$(0,0,14)$\\
$(5,14,17)$&$1,\varphi,\varphi,\varphi,\varphi$&$(11,6,0)$\\
$(5,14,20)$&$1,\omega,\omega,\omega,\omega$&$(0,6,14)$\\
$(6,18,9)$&$1,1,\frac32,1,\frac32$&$(0,9,0)$\\
$(6,18,10)$&$1,1,\frac{11}{10},1,\frac{11}{10}$&$(10,0,0)$\\
$(6,18,19)$&$1,1,\theta,1,\theta$&$(10,9,0)$\\
$(8,31,34)$&$1,1,1,1,1$&$(0,34,0)$\\
\bottomrule
\end{longtable}
\end{center}

\begin{center}
\begin{longtable}{ll}
\caption{Realizations of the remaining $29$ tuples obtained by the same
construction; the $80$th tuple is Example~\ref{ex:bridge}.}\label{tab:real30}\\
\toprule
$(m,n,x,y,z)$ & $(d_{23},d_{34},d_{13},d_{24},d_{14})$\\
\midrule
\endfirsthead
\toprule
$(m,n,x,y,z)$ & $(d_{23},d_{34},d_{13},d_{24},d_{14})$\\
\midrule
\endhead
$(1,1,0,0,1)$&$\frac32,1,\frac32,2,2$\\
$(1,1,0,0,2)$&$\frac{11}{10},1,\frac32,\frac32,1$\\
$(1,1,1,0,1)$&$\gamma,1,\frac32,\frac32,2$\\
$(1,1,1,0,2)$&$\beta,1,\frac32,\alpha,1$\\
$(1,1,2,0,1)$&$\frac54+\eta,\frac54,\frac74,\frac54,1$\\
$(1,1,2,0,2)$&$\frac{11}{10},1,\alpha,\frac32,1$\\
$(1,1,2,0,3)$&$\alpha,1,\frac32,1,1$\\
$(1,1,3,0,0)$&$\frac54,\frac32,1,1,1$\\
$(1,1,3,0,1)$&$\frac54+\eta,\frac54,\frac54+\eta,\frac54,1$\\
$(1,1,3,0,2)$&$\beta,1,\alpha,\alpha,1$\\
$(1,1,4,0,1)$&$1,\frac54+\eta,\frac54,\frac54+\eta,\frac54$\\
$(2,3,2,0,3)$&$\alpha,1,\frac32,\alpha,2$\\
$(2,3,2,0,6)$&$\alpha,1,\frac32,\alpha,1$\\
$(2,3,3,0,0)$&$\frac32,1,\frac32,\frac32,\frac54$\\
$(2,3,3,0,3)$&$\gamma,1,\frac32,\frac32,\frac32$\\
$(2,3,4,0,3)$&$\beta,\alpha,\alpha,\frac54,1$\\
$(2,3,4,0,6)$&$\alpha,\frac32,1,\alpha,1$\\
$(2,3,5,0,3)$&$\gamma,\frac32,\frac32,\frac32,1$\\
$(2,3,6,0,0)$&$\frac32,1,\frac54,\frac32,1$\\
$(2,3,7,0,3)$&$\beta,\alpha,\alpha,\alpha,1$\\
$(3,6,0,0,6)$&$\frac{11}{10},\frac32,\frac32,\frac32,1$\\
$(3,6,0,3,6)$&$1,\omega,\omega,\omega+2\eta,\omega$\\
$(3,6,3,0,0)$&$\frac{11}{10},\frac54,\frac{11}{10},\frac{11}{10},1$\\
$(3,6,3,3,0)$&$\varphi,\frac32,\varphi,\varphi,1$\\
$(3,6,5,0,6)$&$\alpha,\beta,\beta,\beta,1$\\
$(3,6,5,3,0)$&$\varphi,\varphi,2\varphi-1,\varphi,1$\\
$(3,6,5,3,6)$&$1,\omega,\omega,\omega+\eta,\omega$\\
$(3,6,8,3,0)$&$\varphi,2\varphi-1,\varphi,\varphi,1$\\
$(4,10,12,0,0)$&$1,\frac{11}{10},1,1,1$\\
\bottomrule
\end{longtable}
\end{center}

\begin{example}[The bridge tuple $(3,6,3,0,6)$]\label{ex:bridge}
Let $X=4\eta+\eta^2/2$, $H=\sqrt{16-1/4}$, $K=\sqrt{16-(X-1/2)^2}$ and place
the sites at
\[1=(-\tfrac12,0),\quad 2=(X,K),\quad 3=(\tfrac12,0),\quad 4=(0,H).\]
The distances are
$(d_{12},d_{23},d_{34},d_{13},d_{24},d_{14})=(4+\eta,4,4,1,q,4)$ with
$1.3<q<1.4$. All edges are available; $13,24$ are the fixed short edges, three
bridges have length $4$ and the fourth exactly $\eta$ more; three overlays and six
widenings of $13$ win, giving $(3,6,3,0,6)$.
\end{example}

\begin{table}[ht]
\centering
\caption{The $80$ attained tuples $(m,n,x,y,z)$. Each line fixes $(m,n,y,z)$ and
lists all attained $x$.}\label{tab:refined}
\begin{tabular}{rrrrl}
\toprule
$m$&$n$&$y$&$z$&attained $x$\\
\midrule
1&1&0&0&1, 2, 3, 4, 5\\
1&1&0&1&0, 1, 2, 3, 4\\
1&1&0&2&0, 1, 2, 3\\
1&1&0&3&0, 2, 3, 4, 5\\
2&3&0&0&2, 3, 4, 5, 6, 7, 8, 10\\
2&3&0&3&0, 2, 3, 4, 5, 7\\
2&3&0&6&0, 2, 4, 6, 8, 10\\
3&6&0&0&3, 5, 6, 8, 10, 11\\
3&6&0&6&0, 3, 5\\
3&6&0&12&0, 3, 10\\
3&6&3&0&0, 3, 5, 6, 8, 11\\
3&6&3&6&0, 5\\
4&9&0&0&4, 6, 10, 12\\
4&9&0&9&0, 4, 6, 10, 12\\
4&10&0&0&12\\
4&10&12&0&0, 12\\
5&14&0&0&11\\
5&14&0&14&0\\
5&14&6&0&0, 11\\
5&14&6&14&0\\
6&18&0&0&10\\
6&18&9&0&0, 10\\
8&31&34&0&0\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorems~\ref{thm:joint} and \ref{thm:refined}]
Upper bounds: Section~\ref{sec:caseA}. Attainment: Proposition~\ref{prop:realize}.
The tuple $(3,6,5,3,6)$ is the only line of Table~\ref{tab:refined} with $x,y,z>0$.
The pairs $(m,n)$ and the values of $r$ are read off.
\end{proof}

\begin{remark}
The refined tuple is not determined by the triple: for instance $(3,6,14)$ is
realized both as $(11,3,0)$ and as $(5,3,6)$. The source records further assert
that exactly two shapes realize $(3,6,5,3,6)$; that claim rests on a separate
rational computation and is not used here.
\end{remark}

\section{Rigidity}\label{sec:rigidity}

\subsection{Recovering the lengths}\label{subsec:highlin}
Suppose $r\ge16$. By Proposition~\ref{prop:caseB} some edge, labelled $12$, is
unavailable, and $(\cS,\cU,F,h)$ is one of the $23$ quadruples of Computational
Proposition~\ref{cprop:enum}(d). Consider the unknowns
$d_{23},d_{34},d_{13},d_{24},d_{14},L,\delta$ and the linear equations
\[
\textstyle\sum_{e\in T}d_e=L\ (T\in\cS),\qquad \sum_{e\in U}d_e=L+\delta\ (U\in\cU),
\]
together with the normalization: if $F\ne\varnothing$, $d_e=1$ for $e\in F$ and
$\delta=\eta$, and if moreover $h>0$, $d_f=\omega$ for each marked addition $f$;
if $F=\varnothing$ (then $h>0$ by Computational
Proposition~\ref{cprop:enum}(e)), $d_f=1$ for each marked addition and
$\delta=\tau$. These are valid by Theorem~\ref{thm:lists} and
Proposition~\ref{prop:reduction} (when $h>0$ the marked lists win, so
$\delta=d_f\tau$). By Computational Proposition~\ref{cprop:enum}(d) the system has
rank $7$, so the five lengths other than $d_{12}$ are determined up to scale. Since
$12$ is unavailable, $d_{12}>d_i+s/3$ whenever $v\in\cS$, $i\in v$ and
$v-i+12\in\cT$; by (d) this makes $d_{12}$ \emph{strictly the longest} distance.
After the endpoint swaps $1\leftrightarrow2$, $3\leftrightarrow4$, the $23$
solutions reduce to the ten rows of Table~\ref{tab:ten} (normalized so that
$s=1$), by Computational Proposition~\ref{cprop:enum}(e).

\subsection{The sixth distance}
Write $(a,\beta_1,c,p,q,\zeta)=(d_{12},d_{23},d_{34},d_{13},d_{24},d_{14})$ and
\[
\begin{gathered}
\Xi=p^2+c^2-\zeta^2,\quad \Upsilon=\beta_1^2+c^2-q^2,\\
\mathsf U=4c^2p^2-\Xi^2,\quad\mathsf V=4c^2\beta_1^2-\Upsilon^2,\quad
\mathsf H=2c^2(p^2+\beta_1^2-a^2)-\Xi\Upsilon.
\end{gathered}
\]

\begin{lemma}[Opposite sides]\label{lem:sign}
\evP\ Suppose $a$ is strictly the longest of the six distances and
$0\le\Xi,\Upsilon\le2c^2$. Then sites $1$ and $2$ lie strictly on opposite sides
of the line $34$, and
\begin{equation}\label{eq:sixth}
a=\sqrt{p^2+\beta_1^2+\frac{\sqrt{\mathsf U\mathsf V}-\Xi\Upsilon}{2c^2}}.
\end{equation}
\end{lemma}
\begin{proof}
Put $3$ at the origin and $4$ at $(c,0)$. The projections of $1,2$ on the line
$34$ are $\Xi/(2c)$ and $\Upsilon/(2c)$; if their signed heights are $u,v$, then
$\mathsf U=4c^2u^2$, $\mathsf V=4c^2v^2$ and $\mathsf H=4c^2uv$ (expand
$a^2=(\Xi-\Upsilon)^2/(4c^2)+(u-v)^2$), so $\mathsf H^2=\mathsf U\mathsf V$. One
checks the polynomial identities
\[
\begin{aligned}
\mathsf U-\mathsf H&=(2c^2-\Xi)(p^2+a^2-\beta_1^2)+\Xi(\zeta^2+a^2-q^2),\\
\mathsf V-\mathsf H&=(2c^2-\Upsilon)(\beta_1^2+a^2-p^2)+\Upsilon(q^2+a^2-\zeta^2).
\end{aligned}
\]
Since $a$ is strictly longest, the brackets are positive, and the coefficients
are nonnegative with sum $2c^2>0$. Hence $\mathsf U>\mathsf H$ and $\mathsf
V>\mathsf H$. If $\mathsf H\ge0$ this gives $\mathsf U\mathsf V>\mathsf H^2$, a
contradiction. Thus $\mathsf H<0$, i.e.\ $uv<0$, $\mathsf H=-\sqrt{\mathsf
U\mathsf V}$, and solving for $a^2$ gives \eqref{eq:sixth}.
\end{proof}

In every row of Table~\ref{tab:ten}, each of the pairs
$(p,\zeta)$ and $(\beta_1,q)$ is either equal or equal to $\{1,c\}$ with $c\ge1$, so
both projections lie in the closed segment $[3,4]$ and $0\le\Xi,\Upsilon\le2c^2$.
Hence Lemma~\ref{lem:sign} applies and $a$ is given by \eqref{eq:sixth}.

\begin{table}[ht]
\centering
\caption{The ten shapes with $r\ge16$. Lengths
$(d_{23},d_{34},d_{13},d_{24},d_{14})$ with $s=1$; $d_{12}$ is given by
\eqref{eq:sixth} and is strictly longest.}\label{tab:ten}
\begin{tabular}{rrlll}
\toprule
$r$&$n$&$(d_{23},d_{34},d_{13},d_{24},d_{14})$&$d_{12}\approx$&remark\\
\midrule
16&3&$1,\alpha,\alpha,1,\alpha$&1.895241&\\
17&14&$1,\varphi,\varphi,\varphi,\varphi$&1.962076&\\
19&9&$1,\alpha,\beta,\alpha,\beta$&2.447217&\\
19&18&$1,1,\theta,1,\theta$&1.923723&\\
20&14&$1,\omega,\omega,\omega,\omega$&2.693386&\\
21&9&$\alpha,1,\alpha,\alpha,\alpha$&2.447443&\\
22&6&$1,\alpha,1,\alpha,\alpha$&1.851419&shortest edges meet\\
22&6&$\alpha,\alpha,1,1,\alpha$&1.935844&shortest edges disjoint\\
24&10&$1,\theta,1,1,1$&1.622121&rhombus\\
34&31&$1,1,1,1,1$&$\sqrt3$&two equilateral triangles\\
\bottomrule
\end{tabular}
\end{table}

\begin{example}[The record for $r=24$]
Index the five edges $23,34,13,24,14$ by $1,\dots,5$. One of the records has
$\cS=\{134,135,145,345\}$ and $\cU=\{123,125,234,245\}$, $F=\varnothing$, $h=12$.
Equal minimum sums force $d_{23}=d_{13}=d_{24}=d_{14}$; the next sums force
$d_{34}=d_{23}+\delta$; a marked addition gives $\delta=d_{23}\tau$; and replacing
$14$ in the tree $\{34,24,14\}$ by $12$ is a legal exchange, so
$d_{12}>d_{14}+s/3$. Hence the row $(1,\theta,1,1,1)$: the rhombus with side $1$
and shorter diagonal $1+\tau$.
\end{example}

\subsection{Flexible families}\label{subsec:flex}
\begin{table}[ht]
\centering
\caption{Fifteen flexible families, $0\le u\le 1/1000$; same construction, $s=1$,
$d_{12}$ strictly longest. $B$ is the sum of the five shorter normalized
distances.}\label{tab:flex}
\begin{tabular}{rrlr}
\toprule
$r$&$n$&$(d_{23},d_{34},d_{13},d_{24},d_{14})$&$dB/du$\\
\midrule
1&1&$1,1,\frac54,\frac32+u,\frac32$&1\\
2&1&$1,1,1,\frac54,\frac32+u$&1\\
3&1&$1,1,1,\frac32,\frac32+u$&1\\
4&1&$\frac{11}{10},1,\alpha,\frac32+u,1$&1\\
5&1&$\alpha,1,\frac32+u,1,1$&1\\
6&1&$1,\frac32+u,1,1,\alpha$&1\\
7&3&$\beta,\alpha,\alpha,\frac54+u,1$&1\\
8&3&$\alpha,1,\frac32+u,\alpha,1$&1\\
9&9&$\frac32,1,\frac32+u,\frac32,\frac32+u$&2\\
10&3&$\alpha,\frac32+u,1,\alpha,1$&1\\
11&6&$\alpha+u,\beta+u,\beta+u,\beta+u,1$&4\\
12&3&$1,1,\frac32+u,\alpha,\frac32+u$&2\\
13&9&$1,\frac32+u,\gamma+u,\frac32+u,\gamma+u$&4\\
14&14&$1,2+u,2+u,2+u,2+u$&4\\
15&9&$\alpha,1,\frac32+u,\alpha,\frac32+u$&2\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
(a) For each row of Table~\ref{tab:flex} the source records certify, for all
$u\in[0,10^{-3}]$ simultaneously, that the configuration is a genuine planar
placement (both heights positive), that $d_{12}$ is strictly longest and $s=1$,
and that the second multiplicity is the stated $r$: lengths are written as
affine functions of $u$ and of a bounded parameter enclosing $\eta$, ties are
certified by equality of coefficients, and strict inequalities between all $16$
tree lengths and the thresholds of Theorem~\ref{thm:second} (and, separately,
between all $419$ list prices) by interval bounds. \evC\ \evL\ Since $d_{12}$ is the
unique longest distance and $s=1$, the quantity $B$ is a shape invariant; it is
strictly increasing in $u$, so distinct parameters give distinct shapes. The
family is continuous: in the construction of Section~\ref{sec:realize} the
coordinates are rational functions of the five prescribed lengths together with
square roots of the two quantities $U,V$ that give the squared heights, and
$U,V$ stay strictly positive on $[0,10^{-3}]$ by the certified height bounds.
Hence the points depend continuously, indeed analytically, on $u$.

(b) Section~\ref{subsec:highlin} and Lemma~\ref{lem:sign} show that a placement
with $r\ge16$ has one of the ten normalized distance vectors of
Table~\ref{tab:ten} after relabelling, hence one of ten shapes by
Lemma~\ref{lem:gram}. Conversely each row is realized with the stated $(n,r)$:
nine rows appear in Table~\ref{tab:real50}, and the row $(\alpha,\alpha,1,1,\alpha)$
was checked by the same method (source: \texttt{checks/sharp\_shapes.py}; also
re-evaluated for this paper). The ten rows are pairwise different shapes: the pairs
$(n,r)$ differ except for the two rows with $(6,22)$, and these differ in whether
the two edges of length $1$ share an endpoint, a shape invariant.

(c) Always $r\ge1$, since $c_2$ is attained. If $r\ge16$, every placement with
this $r$ has one of the ten shapes, and at most two rows of Table~\ref{tab:ten}
share a value of $r$. Hence three pairwise different shapes with the same $r$
force $r\le15$.
\end{proof}

\section{Worked examples}\label{sec:examples}

All values below follow from Theorems~\ref{thm:minimum}--\ref{thm:lists} by hand;
they agree with direct evaluation of the $419$ candidate lists.

\begin{example}[The square]
Unit square with sites $1,3,2,4$ in cyclic order, so that $12$ and $34$ are the
diagonals of length $\sqrt2$. The minimum trees are the four Hamiltonian paths
of the boundary cycle: $m=4$, $L=3$, and $n=|\Jset(\cS,\cS)|=10$. For a boundary
path $T$, the omitted side $f$ has $\Pth_T(f)=T$, all of length $1=d_f$, so
$\tau\in G(T)$; the other entries are $\eta$ and $\sqrt2-1$. Hence
$\delta=\tau$. The winners are the $12$ lists $\omega(T,g,f)$ ($4$ trees, $3$
choices of $g$); no split exists (the diagonals are longer), no tree has length
$3+\tau$, and $\delta\ne\eta$. So $(m,n,x,y,z)=(4,10,0,12,0)$ and $r=12$.
\end{example}

\begin{example}[Rhombi]
Keep the side $1$ and let the shorter diagonal be $c\in(1,\sqrt2]$. The list
$\Jset(T,U)$ with $U$ a tree through the short diagonal costs $2L+(c-1)$, and
$\delta=\min(\eta,c-1,\tau)$. For $c<1+\tau$ the winners are $12$ overlays,
$(4,10,12,0,0)$; for $c>1+\tau$ they are the $12$ lists of product $72$,
$(4,10,0,12,0)$; at $c=1+\tau$ both groups tie and $r=24$, the unique maximum in
its row (Table~\ref{tab:ten}).
\end{example}

\begin{example}[Two equilateral triangles]
For the rhombus with angle $60^\circ$, five distances equal $1$ and the long
diagonal is $\sqrt3$. All eight trees avoiding the long diagonal are minimum,
$m=8$, $n=31$, $\delta=\tau$, and the $34$ product-$72$ lists avoiding the long
edge ($24$ with four and $10$ with five active edges) all win: $r=34$, the global
maximum.
\end{example}

\begin{example}[Small $r$]
Four equally spaced collinear sites ($1,2,3,4$ at $0,1,2,3$ on a line) have a unique minimum tree (the path), $\delta=\eta$, and
the three unit edges can each be widened: $(1,1,0,0,3)$. An equilateral triangle
with its centre has a unique minimum tree (the star) and again $(1,1,0,0,3)$,
with $\delta=s\eta$, $s=1/\sqrt3$. A $1\times2$ rectangle gives $(2,3,4,0,0)$
with $\delta=\sqrt5-2$.
\end{example}

\section{Reproducibility and evidence}\label{sec:repro}

\subsection{Three kinds of evidence}
\begin{enumerate}[label=(\alph*)]
\item \emph{Conventional proofs in this paper:} Theorems~\ref{thm:feasibility},
\ref{thm:minimum}, \ref{thm:second}, \ref{thm:lists}; Lemmas~\ref{lem:Fcap}--\ref{lem:gram};
Proposition~\ref{prop:caseB} and Corollary~\ref{cor:caseB};
Proposition~\ref{prop:reduction}; Lemma~\ref{lem:sign}.
\item \emph{Exhaustive finite computation:} Proposition~\ref{prop:mn} (the $51$
closed pools); Computational Proposition~\ref{cprop:enum} (link assertions, the
$1{,}083$ triples $(\mathcal S,\mathcal U,F)$, the $78$ tuples, the $23$ high
records with their rank-$7$ systems and longest-edge certificates); the
verification of the realizations (Proposition~\ref{prop:realize}) and of the
flexible families (Theorem~\ref{thm:rigidity}(a)) by exact rational interval
arithmetic.
\item \emph{Lean~4, kernel-checked:} the declarations in
Table~\ref{tab:lean}. For this paper the source script \texttt{checks/verify.sh}
was rerun on a copy of the source directory with Lean~4.32.1 and the pinned
mathlib commit \texttt{520045ab}. It exited successfully after about
$51$ minutes and reported $228$ local modules, $1{,}442$ audit signatures,
$26$ pinned signatures, $47$ dependency checks and a passing fresh kernel
replay; the regenerated ledgers were byte-identical to the recorded ones. A
separate \texttt{\#print axioms} run on $34$ key declarations showed dependence
only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
No \texttt{sorry}, \texttt{axiom}, \texttt{native\_decide},
\texttt{implemented\_by} or \texttt{extern} occurs; finite case checks use
\texttt{decide +kernel}, which adds no trusted code. In particular the
classifications that the enumerations in (b) establish, namely
Theorems~\ref{thm:joint}, \ref{thm:refined} and~\ref{thm:rigidity}(b), are
also kernel-checked, not only computed in Python. The intermediate counts in
Computational Proposition~\ref{cprop:enum}(a) are program outputs, not Lean
statements.
\end{enumerate}

\begin{table}[ht]
\centering\footnotesize
\caption{Lean declarations cited (namespace \texttt{WireAudit.Four} unless
stated); rebuilt and kernel-replayed for this paper. The last column says what
the declaration covers.}\label{tab:lean}
\begin{tabularx}{\linewidth}{llX}
\toprule
declaration & file & content\\
\midrule
\texttt{feasibility}, \texttt{original\_criterion} & \texttt{FeasibleFour.lean} & Theorem~\ref{thm:feasibility}\\
\texttt{One.product} & \texttt{FourProduct.lean} & Lemma~\ref{lem:four}\\
\texttt{optimal\_iff}, \texttt{unique\_iff} & \texttt{FourMinimum.lean} & Theorem~\ref{thm:minimum} except \eqref{eq:productbound}\\
\texttt{all\_winners} & \texttt{SecondLists.lean} & Theorem~\ref{thm:lists}\\
\texttt{runner\_iff} & \texttt{Runners.lean} & Theorem~\ref{thm:second}\\
\texttt{omit\_first} & \texttt{MissingEdge.lean} & Lemma~\ref{lem:missing} (with $12$ shortest; general case by relabelling)\\
\texttt{complete\_spectrum} & \texttt{PlanarSpectrum.lean} & Proposition~\ref{prop:mn}\\
\texttt{Cone.cross\_spread} & \texttt{CrossSpread.lean} & inequality of Lemma~\ref{lem:spread}\\
\texttt{near\_fifteen} & \texttt{FourBridges.lean} & $m\le3$, $r\le15$ in Proposition~\ref{prop:caseB}\\
\texttt{joint\_spectrum}, \texttt{joint\_size} & \texttt{JointSpectrum.lean} & Theorem~\ref{thm:joint}; attainment direction covers Proposition~\ref{prop:realize}\\
\texttt{runner\_spectrum}, \texttt{excluded\_counts} & \texttt{JointSpectrum.lean} & values of $r$\\
\texttt{product\_spectrum}, \texttt{product\_size} & \texttt{MixSpectrum.lean} & Theorem~\ref{thm:refined}\\
\texttt{ten\_shapes} & \texttt{HighClasses.lean} & Theorem~\ref{thm:rigidity}(b)\\
\texttt{rigidity\_threshold} & \texttt{MovingThreshold.lean} & Theorem~\ref{thm:rigidity}(a),(c)\\
\texttt{three\_force\_interval} & \texttt{MovingThreshold.lean} & Theorem~\ref{thm:rigidity}(c)\\
\bottomrule
\end{tabularx}
\end{table}
\subsection{Correspondence of formal and informal statements}
The following points were checked by reading the Lean definitions.
\begin{itemize}
\item \texttt{One w} asserts exact equality of the contracted network with the
four-label diagonal, for complex tables indexed by the merged widths, and is
proved equivalent to the existence of complex-linear local maps. The feasibility
criterion is a theorem (\texttt{feasibility : One w} $\leftrightarrow$
\texttt{PartitionBounds w}), not an assumption.
\item Prices use the real logarithm and Euclidean distances of points of
$\R^2$. The optimal and second-price sets range over \emph{all} width lists.
The $419$ candidate lists and the rational length encodings are proof devices
whose adequacy is itself proved in Lean.
\item \texttt{SameShape} means equality of the six normalized distances after a
permutation of the sites. Hence \texttt{ten\_shapes} counts normalized distance
classes. The identification with similarity classes (Lemma~\ref{lem:gram}) is a
conventional argument.
\item \texttt{ShapeFamily} is a map on $[0,1]$ that is injective on shapes; it
does not require continuity. Continuity of the explicit families is proved
conventionally in Section~\ref{subsec:flex}.
\item The Lean development uses complex local maps; the statement for real maps
follows from the $0/1$ realizations and complexification.
\end{itemize}

\subsection{Reproduction}
The local verification records include \texttt{bash checks/verify.sh} (full Lean build from
pinned inputs; requires Lean~4.32.1 with \texttt{leanchecker}, the matching
mathlib cache at commit \texttt{520045ab}, and two sibling directories holding
the pinned upstream library at commit \texttt{0904e64a} and the original notes,
located through the variables \texttt{WIRE\_REPO}, \texttt{WIRE\_ORIGINAL},
\texttt{WIRE\_PACKAGES}) and Python~3
scripts using only the standard library, notably
\texttt{checks/joint\_spectrum.py}, \texttt{checks/product\_spectrum.py},
\texttt{checks/sharp\_shapes.py}, \texttt{checks/moving.py} and
\texttt{checks/profiles.py}. An independent re-implementation of the feasibility
certificates, the enumeration of Section~\ref{sec:caseA}, the $23$ high records
and a high-precision evaluation of all realizations was carried out for this
paper and agrees with the source numbers. This re-implementation and the
independent checks by the referees were written by AI agents of the same model
family as the system that drafted the paper (see the disclosure); they share
the reduction of Section~\ref{sec:caseA} but not code. The configuration
searches cited in Section~\ref{sec:limits} are recorded in \texttt{code/search}.

The published reproduction materials, including the frozen verification archive, computational checks, and audit records, are available in the \href{https://github.com/shenxijia6-lang/atg-four-site-wire-costs/tree/ceea61c2d5299f82e0cb86e018ab666ee1df7536}{public GitHub repository} (commit \texttt{ceea61c}). The TeX-only deposit does not include these files. The repository documents a public replay adapter that omits only checks of four private historical-note inputs; its preflight was tested, but the complete public replay was not rerun for the upload. The original fresh kernel replay described above remains the recorded verification evidence.

\section{Limitations}\label{sec:limits}

\begin{itemize}
\item This paper concerns one fixed finite model: exactly four sites in the
Euclidean plane, four output labels, one exact term, one shared index per pair,
no auxiliary sites. It is \emph{not} a proof, or a disproof, of the broader
conjecture that motivated the model, and none of the statements is claimed to
extend to more sites, more labels, several terms, approximate realization or
other targets.
\item Counts are of labelled width lists; a list may have many realizations, and
the multiplicities say nothing about the space of local maps.
\item Only exact realizations are treated. Approximate (border) realizations
can be strictly cheaper: already at three sites the border subrank of
$\langle 2,2,3\rangle$ is $4$ (Remark~\ref{rem:exact}).
\item Planarity is used only in the missing-edge lemma, in the all-available
case (spread inequality and four-bridge argument), and in the shape geometry of
Section~\ref{sec:rigidity}. Feasibility, the minimum and the second-price
formula hold for arbitrary positive edge lengths.
\item The upper bounds in Theorems~\ref{thm:joint}--\ref{thm:rigidity} depend on
an exhaustive finite enumeration and the realizations on exact interval
arithmetic. These are not checkable by hand in full. The enumeration has been
carried out by the source scripts and by three further programs written by AI
agents for this paper (same reduction, independent code), and the resulting
classifications are kernel-checked in Lean. No independent \emph{method} for the upper
bound, as opposed to independent code, has been carried out.
\item Two steps are conventional proofs outside the formalization: the
identification of normalized distance classes with similarity classes, and the
continuity of the flexible families. Searches over $3{,}102{,}743$ configurations (exact lattice, circle and
collinear placements; configurations solved to force ties involving $\log_2 3$
and $\log_2 5$, evaluated with tolerance $10^{-9}$; random and bridge
placements) found no multiplicity outside the claimed sets after one
tolerance-induced flag was resolved at $60$ digits. The code and logs are in
the retained local verification directory \texttt{code/search}. Such searches are evidence, not
proof.
\item The internal reviews recorded in the source were not external peer
review.
\end{itemize}

\section{Related work}\label{sec:related}

\subsection*{Earlier finite wire-cost manuscripts}
Two preprints in the same programme, both openly described by their host as
primarily AI-generated and not yet human-checked, treat the same exact
shared-index model in other regimes. The preprint
\cite{hexagon:2612.06946v1} studies three sites; for one exact term and four
labels it shows that the minimum price is twice the sum of the two shortest
edges. That is the three-site case of Theorem~\ref{thm:minimum}, since the
minimum spanning tree of a triangle consists of its two shortest sides. The
preprint \cite{hexagon:2612.06938v1} studies near-collinear triangles,
non-commuting limits, and how the four-site minimum changes as a point enters
the convex hull. Neither treats second prices, multiplicities or rigidity,
which are the subject of the present paper. Both preprints were deposited by the same submitting contributor and
belong to the same research programme. The earlier work \cite{OpenAI2026Euclidean,OpenAI2026ATG} and its reformulation in \cite{BryantTupper2026ETG} provide context for the geometry-weighted model. The present finite exact problem is studied independently of the results and conjectures in those manuscripts.

\subsection*{Diversities}
Bryant and Tupper \cite[\S\S2--3, 6]{BryantTupper2026ETG} recast the asymptotic prices of
this tensor geometry as spectral diversities and compare them with the Steiner
diversity; for background on diversities see
\cite{BryantTupper2012Hyperconvexity,BryantTupper2014Hypergraphs,BryantTupper2016Symmetric,BryantNiesTupper2017Separable,BryantTupper2026Linear}.
Our setting is one-shot and allows no auxiliary sites. That is why minimum
spanning trees appear here rather than Steiner trees
\cite{GilbertPollak1968}. We found no treatment there of finite exact prices,
next prices or multiplicities.

\subsection*{Tensor restriction and tensor networks}
At three sites the shared-index tensor is a matrix multiplication tensor and
feasibility is a subrank question; see Remark~\ref{rem:exact} and
\cite{KoppartyMoshkovitzZuiddam2023,Strassen1987Relative}. At four sites the
shared-index tensor is the graph tensor of $K_4$ with edge dimensions $w_e$,
and feasibility is restriction of that graph tensor to the unit tensor
$\langle 4\rangle$. The asymptotic rate of extracting GHZ states from products of GHZ
states shared by subsets of parties, which includes the graph tensor of $K_4$, was
determined by Vrana
and Christandl \cite{VranaChristandl2017GHZshares,VranaChristandl2019Combinatorial};
asymptotic and spectral theory of graph tensors is developed in
\cite{ChristandlVranaZuiddam2019GraphTensors,ChristandlVranaZuiddam2023Universal}.
Tensor-network ranks and the geometry and resource theory of tensor network
states are studied in
\cite{YeLim2018TNR,LandsbergQiYe2012,ChristandlLuciaVranaWerner2020,ChristandlGesmundoFrancaWerner2021,BernardiDeLazzariGesmundo2023,ChristandlGesmundoLysikovSteffan2024,ChristandlEtAl2024ResourceTN}.
Bipartite cut bounds and their failure to be tight in general appear in the
quantum max-flow/min-cut literature \cite{CuiEtAl2016QMaxFlow} and in
holographic and random tensor networks
\cite{PastawskiYoshidaHarlowPreskill2015,HaydenEtAl2016RTN}. Our partition
condition is a multipartite, one-shot analogue for the four-label diagonal
target. We did not find a prior treatment of the length-weighted cost
$\sum_e d_e\log_2 w_e$ for exact realizations with integer bond dimensions.

\subsection*{Spanning trees}
Writing $c_e=\log_2 w_e$, the condition of Theorem~\ref{thm:feasibility} reads
$\sum_{e\text{ crossing }\mathcal P}c_e\ge 2(|\mathcal P|-1)$. This is exactly
the capacitated (fractional) form of the Nash-Williams--Tutte partition
condition for packing two
spanning trees with capacities $c_e$ \cite{NashWilliams1961,Tutte1961}.
Integrality of the spanning tree polytope \cite{Edmonds1971Greedy} then makes
the lower bound $c(w)\ge 2L$ of Theorem~\ref{thm:minimum} expected once
feasibility is known; the same quantity is the broadcast capacity of an
undirected network \cite{LiLiLau2009}. What is specific to the present model is
the integrality of the widths (including widths $3$ and $5$), the exact
description of all optimal lists, and the second price. Counting minimum
spanning trees \cite{BroderMayr1997}, enumerating $k$ best spanning trees
\cite{Gabow1977,KatohIbarakiMine1981,Eppstein1992} and matroid sums
\cite{GabowWestermann1992} are classical. We found no prior classification of
joint tie counts such as $(m,n,r)$, nor any rigidity statement of the kind in
Theorem~\ref{thm:rigidity}.

\subsection*{Scope of this search}
The literature search was targeted, not exhaustive. MathSciNet and zbMATH were
not searched, and several sources were consulted only through their abstracts.
Absence of a matching result is reported as such and is not a claim of
priority.

\section{Future work}\label{sec:future}
The source records contain further, separately evidenced results on the complete
second-price sets (pair classes, limiting relations and connected components),
which are outside the scope of this paper. Natural next questions are the
analogous spectra for more sites or labels and for several terms.

\newpage
\section*{Disclosure of AI assistance}
Xi-jia SHEN initiated and organized this human-directed AI research and is
the submitting contributor. AI systems (including OpenAI models and Claude,
Anthropic) carried out the main mathematical derivations, Lean formalization,
computational checks, literature search, drafting, and internal review. The
text is primarily AI-generated. The review passes used separate contexts but
are not independent human peer review. No part of the proofs is claimed to have
been checked and understood by a human at the time of submission. The Lean
kernel checks the formal declarations identified in Section~\ref{sec:repro};
the correspondence between these declarations and the prose remains subject
to independent scrutiny.

This preliminary research is shared to invite critical examination by the
mathematical community, including corrections and relevant prior work. A
concrete entry point is the rigidity threshold in Theorem~\ref{thm:rigidity}
and the worked rhombus example in Section~\ref{sec:examples}, where the two
families of second-price lists tie. The scope of the exact model and the
convention for the second \emph{distinct} price are particularly important
when checking these statements.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\newcommand{\etalchar}[1]{$^{#1}$}


\begin{thebibliography}{CGSFW21}

\bibitem[BDLG23]{BernardiDeLazzariGesmundo2023}
Alessandra Bernardi, Claudia De~Lazzari, and Fulvio Gesmundo, \emph{Dimension
  of tensor network varieties}, Communications in Contemporary Mathematics
  \textbf{25} (2023).

\bibitem[BM97]{BroderMayr1997}
Andrei~Z. Broder and Ernst~W. Mayr, \emph{Counting minimum weight spanning
  trees}, Journal of Algorithms \textbf{24} (1997), 171--176.

\bibitem[BNT17]{BryantNiesTupper2017Separable}
David Bryant, Andr{\'e} Nies, and Paul Tupper, \emph{A universal separable
  diversity}, Analysis and Geometry in Metric Spaces \textbf{5} (2017),
  138--151.

\bibitem[BT12]{BryantTupper2012Hyperconvexity}
David Bryant and Paul~F. Tupper, \emph{Hyperconvexity and tight-span theory for
  diversities}, Advances in Mathematics \textbf{231} (2012), no.~6, 3172--3198.

\bibitem[BT14]{BryantTupper2014Hypergraphs}
David Bryant and Paul~F. Tupper, \emph{Diversities and the geometry of hypergraphs}, Discrete
  Mathematics \& Theoretical Computer Science \textbf{16} (2014), no.~2.

\bibitem[BT16]{BryantTupper2016Symmetric}
David Bryant and Paul Tupper, \emph{Constant distortion embeddings of symmetric
  diversities}, Analysis and Geometry in Metric Spaces \textbf{4} (2016).

\bibitem[BT26a]{BryantTupper2026ETG}
David Bryant and Paul Tupper, \emph{Euclidean tensor geometry and diversity theory}, 2026, v1
  submitted 21 December 2026.

\bibitem[BT26b]{BryantTupper2026Linear}
David Bryant and Paul Tupper, \emph{Linear and sublinear diversities}, Discrete \& Computational
  Geometry \textbf{77} (2026).

\bibitem[CFS{\etalchar{+}}16]{CuiEtAl2016QMaxFlow}
Shawn~X. Cui, Michael~H. Freedman, Or~Sattath, Richard Stong, and Greg Minton,
  \emph{Quantum max-flow/min-cut}, Journal of Mathematical Physics \textbf{57}
  (2016), 062206.

\bibitem[CGLS24]{ChristandlGesmundoLysikovSteffan2024}
Matthias Christandl, Fulvio Gesmundo, Vladimir Lysikov, and Vincent Steffan,
  \emph{Partial degeneration of tensors}, SIAM Journal on Matrix Analysis and
  Applications \textbf{45} (2024), 771--800.

\bibitem[CGSFW21]{ChristandlGesmundoFrancaWerner2021}
Matthias Christandl, Fulvio Gesmundo, Daniel Stilck~Fran{\c{c}}a, and Albert~H.
  Werner, \emph{Optimization at the boundary of the tensor network variety},
  Physical Review B \textbf{103} (2021).

\bibitem[CLS{\etalchar{+}}24]{ChristandlEtAl2024ResourceTN}
Matthias Christandl, Vladimir Lysikov, Vincent Steffan, Albert~H. Werner, and
  Freek Witteveen, \emph{The resource theory of tensor networks}, Quantum
  \textbf{8} (2024), 1560.

\bibitem[CLVW20]{ChristandlLuciaVranaWerner2020}
Matthias Christandl, Angelo Lucia, P{\'e}ter Vrana, and Albert~H. Werner,
  \emph{Tensor network representations from the geometry of entangled states},
  SciPost Physics \textbf{9} (2020), no.~3, 042.

\bibitem[CVZ19]{ChristandlVranaZuiddam2019GraphTensors}
Matthias Christandl, P{\'e}ter Vrana, and Jeroen Zuiddam, \emph{Asymptotic
  tensor rank of graph tensors: beyond matrix multiplication}, computational
  complexity \textbf{28} (2019), 57--111.

\bibitem[CVZ23]{ChristandlVranaZuiddam2023Universal}
Matthias Christandl, P{\'e}ter Vrana, and Jeroen Zuiddam, \emph{Universal points in the asymptotic spectrum of tensors}, Journal
  of the American Mathematical Society \textbf{36} (2023), 31--79.

\bibitem[Edm71]{Edmonds1971Greedy}
Jack Edmonds, \emph{Matroids and the greedy algorithm}, Mathematical
  Programming \textbf{1} (1971), 127--136.

\bibitem[Epp92]{Eppstein1992}
David Eppstein, \emph{Finding the $k$ smallest spanning trees}, BIT \textbf{32}
  (1992), 237--248.

\bibitem[Gab77]{Gabow1977}
Harold~N. Gabow, \emph{Two algorithms for generating weighted spanning trees in
  order}, SIAM Journal on Computing \textbf{6} (1977), 139--150.

\bibitem[GP68]{GilbertPollak1968}
E.~N. Gilbert and H.~O. Pollak, \emph{Steiner minimal trees}, SIAM Journal on
  Applied Mathematics \textbf{16} (1968), no.~1, 1--29.

\bibitem[GW92]{GabowWestermann1992}
Harold~N. Gabow and Herbert~H. Westermann, \emph{Forests, frames, and games:
  Algorithms for matroid sums and applications}, Algorithmica \textbf{7}
  (1992), 465--497.

\bibitem[HNQ{\etalchar{+}}16]{HaydenEtAl2016RTN}
Patrick Hayden, Sepehr Nezami, Xiao-Liang Qi, Nathaniel Thomas, Michael Walter,
  and Zhao Yang, \emph{Holographic duality from random tensor networks},
  Journal of High Energy Physics \textbf{2016} (2016).

\bibitem[KIM81]{KatohIbarakiMine1981}
N.~Katoh, T.~Ibaraki, and H.~Mine, \emph{An algorithm for finding {$K$} minimum
  spanning trees}, SIAM Journal on Computing \textbf{10} (1981), 247--255.

\bibitem[KMZ23]{KoppartyMoshkovitzZuiddam2023}
Swastik Kopparty, Guy Moshkovitz, and Jeroen Zuiddam, \emph{Geometric rank of
  tensors and subrank of matrix multiplication}, Discrete Analysis (2023),
  Conference version: CCC 2020, LIPIcs 169, 35:1--35:21,
  doi:10.4230/LIPIcs.CCC.2020.35.

\bibitem[LLL09]{LiLiLau2009}
Zongpeng Li, Baochun Li, and Lap~Chi Lau, \emph{A constant bound on throughput
  improvement of multicast network coding in undirected networks}, IEEE
  Transactions on Information Theory \textbf{55} (2009), 1016--1026.

\bibitem[LQY12]{LandsbergQiYe2012}
J.~M. Landsberg, Yang Qi, and Ke~Ye, \emph{On the geometry of tensor network
  states}, Quantum Information and Computation \textbf{12} (2012), no.~3--4,
  346--354.

\bibitem[NW61]{NashWilliams1961}
C.~St. J.~A. Nash-Williams, \emph{Edge-disjoint spanning trees of finite
  graphs}, Journal of the London Mathematical Society \textbf{s1-36} (1961),
  445--450.

\bibitem[{Ope}26a]{OpenAI2026ATG}
{OpenAI}, \emph{Arithmetic tensor geometry}, OpenAI Math Release,
  model-generated manuscript, December 2026, 11 December 2026 edition;
  \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{source
  manuscript}.

\bibitem[{Ope}26b]{OpenAI2026Euclidean}
{OpenAI}, \emph{Euclidean geometry in the asymptotic spectrum of tensors},
  OpenAI Math Release, model-generated manuscript, November 2026, 24 November
  2026 edition;
  \href{https://github.com/openai/math/tree/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}{source
  manuscript}.

\bibitem[PYHP15]{PastawskiYoshidaHarlowPreskill2015}
Fernando Pastawski, Beni Yoshida, Daniel Harlow, and John Preskill,
  \emph{Holographic quantum error-correcting codes: toy models for the
  bulk/boundary correspondence}, Journal of High Energy Physics \textbf{2015}
  (2015).

\bibitem[SHE26a]{hexagon:2612.06946v1}
Xi-jia SHEN, \emph{Equality and finite wire costs on three sites}, Hexagon
  preprint hexagon:2612.06946v1, December 2026, Version 1, 24 December 2026;
  page states text is primarily AI-generated and not human-checked.

\bibitem[SHE26b]{hexagon:2612.06938v1}
Xi-jia SHEN, \emph{Finite wire costs for a shared index near collinearity}, Hexagon
  preprint hexagon:2612.06938v1, December 2026, Version 1, 24 December 2026;
  page states text is primarily AI-generated and not human-checked.

\bibitem[Str87]{Strassen1987Relative}
Volker Strassen, \emph{Relative bilinear complexity and matrix multiplication},
  Journal f{\"u}r die reine und angewandte Mathematik \textbf{1987} (1987),
  no.~375--376, 406--443, Crossref record lists no author field; authorship per
  KMZ citation [Str87].

\bibitem[Tut61]{Tutte1961}
W.~T. Tutte, \emph{On the problem of decomposing a graph into $n$ connected
  factors}, Journal of the London Mathematical Society \textbf{s1-36} (1961),
  221--230.

\bibitem[VC17]{VranaChristandl2017GHZshares}
P{\'e}ter Vrana and Matthias Christandl, \emph{Entanglement distillation from
  {Greenberger--Horne--Zeilinger} shares}, Communications in Mathematical
  Physics \textbf{352} (2017), no.~2, 621--627.

\bibitem[VC19]{VranaChristandl2019Combinatorial}
P{\'e}ter Vrana and Matthias Christandl, \emph{Distillation of {Greenberger--Horne--Zeilinger} states by
  combinatorial methods}, IEEE Transactions on Information Theory \textbf{65}
  (2019), 5945--5958.

\bibitem[YL18]{YeLim2018TNR}
Ke~Ye and Lek-Heng Lim, \emph{Tensor network ranks}, 2018.

\end{thebibliography}
\end{document}